\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.12in,textheight=8.95in,centering,footskip=28pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{lmodern}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Quasi-Isometries of Purely Real Heintze Groups},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Quasi-isometric classification of solvable Lie groups},
  pdfkeywords={Heintze groups, quasi-isometry, nilpotent Lie groups, homogeneous quasidistances}}
\newtheorem*{mainthm}{Theorem}
\newtheorem*{boundarythm}{Boundary theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{corollary}[lemma]{Corollary}
\newtheorem{proposition}[lemma]{Proposition}
\newcommand{\DOI}[2]{\href{https://doi.org/#1}{\emph{#2}}}
\title{Quasi-Isometries of Purely Real Heintze Groups}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}
  \and Peiwei Wu}
\date{December 29, 2026}

\begin{document}
\maketitle

\begin{abstract}
Two purely real Heintze groups are quasi-isometric if and only if
they are isomorphic. A single isomorphism of the nilpotent Lie
algebras intertwines the derivations, including their nilpotent
parts, up to a positive rescaling of time. At fixed scales a
bilipschitz equivalence of the parabolic boundaries yields a
dilation-equivariant isomorphism.
We extend equivariance along eigenlines to their normal closures
and lift quotient translations by averaging logarithmic displacements
of the map and its inverse. Convexity of suitable sections of the
logarithmic unit balls suffices to retain both bounds. For diagonalizable
dilations of weights $1,b$ with $b>1$, both bounds can be retained
for all homogeneous distances or quasidistances precisely when the
first layer generates the algebra or its intersection with the center
has dimension at most $b$.
\end{abstract}

\section*{Introduction}

How much of an expanding flow on a nilpotent Lie group can one read
from the large-scale geometry of the corresponding semidirect product?
Multiplying the generator of the flow by a positive constant changes
the unit of height. For a purely real flow this is the only ambiguity
up to a change of nilpotent coordinates. This gives the classification
formulated in \cite[Conjectures 19.4 and 19.88]{Cor}.

\begingroup
\spaceskip=.33em plus .15em minus .12em
\begin{mainthm}
For $i=1,2$, let $N_i$ be a finite-dimensional simply connected
nilpotent real Lie group with Lie algebra $\mathfrak n_i$, and let
$D_i$ be a derivation of $\mathfrak n_i$ all of whose eigenvalues are
real and strictly positive. Put
\[
  G_i=N_i\rtimes_{\exp(tD_i)}\mathbb R .
\]
For arbitrary left-invariant Riemannian metrics on the two groups, the
following conditions are equivalent.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\setlength{\itemsep}{2pt}
\item $G_1$ and $G_2$ are quasi-isometric.
\item There exist $c>0$ and a Lie algebra isomorphism
  $A\colon\mathfrak n_1\longrightarrow\mathfrak n_2$ such that
  \[
    AD_1=cD_2 A .
  \]
\item $G_1$ and $G_2$ are isomorphic as Lie groups.
\end{enumerate}
If both nilpotent groups are nontrivial, $c$ is the ratio of the least
eigenvalue of $D_1$ to that of $D_2$.
\end{mainthm}
\endgroup

The difficulty in proving \textup{(ii)} from \textup{(i)} is that
a \emph{single} map must preserve the bracket and intertwine the
full derivations. On the abelian plane the identity and a Jordan
block of eigenvalue one agree on the first axis and on the quotient.
Neither action records the off-diagonal entry $te^t$ of the second flow.

The missing term can lie in a bracket direction. Consider the pair
of five-dimensional Heintze groups in \cite{KLG} with $a=2$.
The nilpotent algebra is
$\mathfrak h_3\oplus\mathbb R T$, with sole bracket $[X,Y]=Z$
up to skew-symmetry. The two derivations $D_\varepsilon$,
$\varepsilon\in\{0,1\}$, act as the identity on $X,Y$ and satisfy
$D_\varepsilon Z=2Z$ and
$D_\varepsilon T=2T+\varepsilon Z$. They agree on the Heisenberg
ideal and on the quotient by it. Yet $e^{tD_1}T=e^{2t}(T+tZ)$,
whereas $e^{tD_0}T=e^{2t}T$. Here the Jordan form distinguishes
the two flows. When an independent generator and a bracket have
the same weight, even the full Jordan form can leave the position
of the bracket undetermined. In Section~\ref{sec:pencil} we vary
the bracket while keeping the derivation matrix fixed.

At fixed scales a bilipschitz equivalence of the parabolic boundaries
yields a dilation-equivariant isomorphism (Section~\ref{sec:scales}).
Even a map commuting with all dilations can itself be nonlinear.
On the abelian plane with gauge $\max(|u|,|w|^{1/2})$, consider
\[
  (u,w)\longmapsto (u+\sqrt{|w|},w).
\]
The inequality $|\sqrt{|w|}-\sqrt{|\widetilde w|}|\le
|w-\widetilde w|^{1/2}$ controls both this map and its inverse.
Rescaling at the origin leaves the shear unchanged. Yet adding $t$
to $u$ adds precisely $t$ to the first coordinate of the image,
independently of the base point. This suggests looking first for
such exact increments along an eigenline.

\paragraph{Earlier work.}
Pansu \cite[Corollary~12.4]{Pan} proved the Carnot-type case and
referred to Hamenst\"adt's dissertation \cite{Ham} for the general
case. As Cornulier records just before \cite[Conjecture~19.88]{Cor},
Hamenst\"adt stated the classification as a theorem and later
recommended treating it as a conjecture. It also appears as
Conjecture~H3 in \cite{KLG}.

For abelian nilradicals Xie \cite[Corollary~1.3]{Xie14} obtained
the classification by real-part Jordan forms, even for nonreal spectrum.
He also treated diagonalizable derivations on Heisenberg groups
\cite[Theorem~1.2]{Xie15}. In general, Carrasco Piaggio and Sequeira
\cite[Theorems~1.1 and~1.3]{CPS} recovered the characteristic
polynomial up to rescaling of time, and for Heisenberg groups they
recovered the full Jordan form.

The boundary geometry also detects subgroups. Carrasco Piaggio
\cite[Theorem~1.1 and Corollary~1.9]{CP} used Orlicz cohomology to
distinguish Carnot type from non-Carnot type. In the latter case
every self quasi-isometry fixes the distinguished boundary point
and preserves a distinguished foliation. Kivioja, Le Donne and
Nicolussi Golo \cite[Proposition~1.5 and Theorem~A]{KLG} describe
the reduction to bilipschitz equivalence after rescaling. For
homogeneous distances they show that, for each $s\ge1$, a
bilipschitz equivalence preserves cosets of the subgroup generated
by the generalized weight spaces of weights at most $s$, as well
as cosets of its iterated normalizers.

Conjugation on a normal subgroup records brackets with vectors
outside its Lie algebra.
Dymarz, Fisher and Xie \cite[Theorem~1.9]{DFX} proved the
classification within the union of the Carnot and Carnot-by-Carnot
families. Their fiber calculation \cite[Lemma~5.1]{DFX} concerns
a bilipschitz self-map $F$ of a diagonal Heintze pair which permutes the cosets of
a connected invariant normal subgroup. If each normalized fiber
map \mbox{$w\mapsto F(g)^{-1}F(gw)$} is an automorphism of the subgroup,
these automorphisms coincide and, when $F$ fixes the identity,
intertwine conjugation by $g$ and by $F(g)$. Section~\ref{sec:fibers}
derives these identities from left equivariance between two groups
with arbitrary real Jordan blocks.

\paragraph{Strategy of the proof.}
The induction takes place on the \emph{original} nilpotent groups.
At each step a bilipschitz map $F$ between them restricts to an
isomorphism $\phi$ of a normal subgroup $I$ onto a normal subgroup
of the target. For all $i\in I$ and all $x$ we have
$F(ix)=\phi(i)F(x)$ and
$F(xi)=F(x)\phi(i)$. The next directions come from the quotient
by $I$. We realize each translation and rescaling used to find
them on the full groups, where both identities persist with the
same $\phi$. Thus a later step can recover a Jordan chain whose
last vector was identified at an earlier step.

To obtain the initial map we normalize the least weights to one
(Sections~\ref{sec:scales}--\ref{sec:density}). A comparison of
heights gives control of relative distances on the boundary.
We then compare the displacement of a short edge with the volume
of the image of a ball. The edge follows, to first order, the last
vector of a longest Jordan chain at weight one. When the common
normalized trace exceeds one, singularity of the image measure
would force the distributional derivative in this direction to
vanish, contradicting injectivity. At a point of positive finite
density we can rescale both groups by the same factor. Trace one
gives a line.

At a suitable base point, a further limit has exact \emph{right}
increments along a prescribed eigenline of least weight
(Section~\ref{sec:line}). The line need not be normal. In
Section~\ref{sec:periods} we conjugate arbitrarily short edges by
large powers of a period to show that the right periods of a
uniformly continuous vector-valued function form a normal subgroup. This has a
representation-theoretic analogue in Austin's nilpotent Mautner
phenomenon \cite[Corollary~5.2]{Aus}. Passing through the central
quotients of the target gives equivariance under \emph{left}
translations by the entire normal closure of the line.

A quotient homomorphism need not lift to a homomorphism. We lift
the translation symmetries of the quotient map
(Sections~\ref{sec:fibers} and~\ref{sec:lift}). Two
lifts with the same fiber identities differ by a shift in the center
of the image subgroup. Ambient conjugation can act nontrivially on it.
Once the adjoint action transports the shift at the first endpoint
of an edge to the second, the logarithm of the displacement is
affine in the shifts. We can therefore average the lifts. The
inverse shifts have the opposite sign and are carried back by
the differential of $\phi^{-1}$. Averaging inverse displacements
therefore gives the lower bound. Section~\ref{sec:finish} completes
the induction and restores the height parameter.

\paragraph{Optimal distortion.}
Convexity of the logarithmic balls at the identity ensures that
averaging preserves both bounds. Only certain sections parallel to
the fiber centers enter the proof.
Section~\ref{sec:limits} treats the possible loss without convexity. On
$\mathbb R^d\times\mathbb R$ with dilations $(x,t)\mapsto(rx,r^bt)$,
$b>1$, both bounds can always be retained for $d\le b$. For $d>b$
a shear can move every vertical increment a definite fraction of its
length off the vertical axis. The first such dimension is the least
Euclidean embedding dimension of the line with distance $|s-t|^{1/b}$.

For diagonalizable dilations of weights $1,b$, both bounds can be
retained for every pair of homogeneous distances precisely when
the first layer generates the algebra or its intersection with the
center has dimension at most $b$. The same criterion holds for
quasidistances (Propositions~\ref{prop:loss} and~\ref{prop:metric}).
A strict gap between the optimal distortions occurs even for
distances arbitrarily close to one another. For quasidistances on
abelian groups, relations among normalized increments on the line
govern the sharp comparison at fixed $b$ as the dimension varies.
Already for weights $1,2$ every pair $1<M\le L<\infty$ occurs,
where $M$ is the optimum over all bilipschitz equivalences and $L$
the optimum over dilation-equivariant isomorphisms
(Propositions~\ref{prop:range} and~\ref{prop:arithmetic}). Thus $M$
can tend to one while $L$ tends to infinity. In fixed dimension
Proposition~\ref{prop:dimension} bounds $L$ by a power of $M$.

\paragraph{Applications.}
Section~\ref{sec:finish} treats expanding flows with rotations.
With the published reductions cited there, the main theorem gives
the internal classification of focal hyperbolic locally compact
groups and an application to nonunimodular
horospherical products with strictly unequal traces. The main and
boundary theorems themselves use finite-dimensional Lie theory,
including the finite Baker--Campbell--Hausdorff (BCH) formula,
measure theory and compactness. Their proofs are independent of
the classification and differentiability results cited above.

\section{Coordinates and homogeneous scales}\label{sec:scales}

The main theorem allows a change of height, so we may normalize
the least weights when passing to the parabolic boundaries. Once
the boundary scales have been fixed, each quotient must carry the
dilations induced from the original group. We describe gauges for
which this passage to a quotient is particularly simple.

Write $N$ for either nilpotent group, $\mathfrak n$ for its Lie algebra
and $D$ for its derivation. Put $\delta_r=\exp((\log r)D)$ for $r>0$,
both on the algebra and on the group. We identify subalgebras with
their exponential subgroups when specifying a subgroup by its Lie
algebra. In exponential coordinates Haar measure is Lebesgue measure
up to a constant and is invariant on both sides. Indeed, in coordinates
adapted to the descending central series, left and right translations
are triangular with identity diagonal blocks.

Write $D=S+J$, with $S$ acting on the real generalized eigenspace $V_a$ by $a$ and $J$
nilpotent. The derivation rule, iterated on two generalized eigenvectors, gives
\[
  [V_a,V_b]\subset V_{a+b}.
\]
Indeed, for $u\in V_a$ and $v\in V_b$ we have
\[
  (D-(a+b)\mathrm{Id})^n[u,v]
   =\sum_{j=0}^n\binom{n}{j}
     [(D-a\mathrm{Id})^j u,(D-b\mathrm{Id})^{n-j}v],
\]
which vanishes for all sufficiently large $n$. Thus $S,J$ are commuting derivations.

If $N$ is nontrivial and $m$ is the least eigenvalue of $D$, the
map $(x,t)\mapsto (x,mt)$ identifies the original group with the
one defined by $D/m$ and transports the given metric to it. We use
this normalization in Sections~\ref{sec:boundary} and~\ref{sec:density}.
The boundary theorem and Sections~\ref{sec:line}--\ref{sec:lift}
allow arbitrary positive weights, with the inherited scales on
subgroups and quotients.

Choose a Euclidean norm with $\langle Dv,v\rangle\ge\epsilon\|v\|^2$ for some
$\epsilon>0$, by shrinking the off-diagonal Jordan entries in a suitable basis. For
$v\ne0$ define $|\exp v|_D$ as the unique $r$ with $\|\delta_{1/r}v\|=1$, and put
$|e|_D=0$. Define
\[
  d(x,y)=|x^{-1}y|_D,\qquad Q=\operatorname{tr}D .
\]
This is a continuous, proper, symmetric left-invariant quasidistance inducing the
ordinary topology, homogeneous of degree one under $\delta_r$. Indeed, the derivative of
$\|e^{tD}v\|^2$ is at least $2\epsilon\|e^{tD}v\|^2$. Thus for $v\ne 0$ the norm
increases strictly from zero to infinity, and the closed gauge ball of radius $r$ at $e$
is the exponential of the image under $\delta_r$ of the closed Euclidean unit ball. The
Jacobian of $\delta_r$ is $r^Q$. Compactness of the product of two unit balls and
scaling give, with $K\ge1$,
\begin{equation}\label{eq:1}
  d(x,z)\le K\max(d(x,y),d(y,z)),\qquad |B(x,r)|=b r^Q.
\end{equation}
Here $B(x,r)$ denotes an open ball, $|B|$ its Haar volume and $b=|B(e,1)|$. Spheres have
zero volume. Any two such gauges are comparable by compactness of the unit sphere.
Throughout, invariance of a subgroup means invariance under every $\delta_r$. On a
connected invariant subgroup the restricted gauge is of the same kind. For a closed
connected invariant normal subgroup $I$, the quotient gauge is
\begin{equation}\label{eq:2}
  \bar d(xI,yI)=\inf_{i\in I}d(x,yi).
\end{equation}
The infimum is attained by properness. Normality makes $x^{-1}yI$ the full set of lifts
of the relative quotient element, so the value is independent of representatives. In
exponential coordinates the quotient unit ball is the image of the original unit ball
under the linear projection, so it has the same description with the quotient norm. On
the orthogonal complement of $\operatorname{Lie} I$ the quotient derivation is
represented by the orthogonal compression of $D$, which retains the same lower bound for
the quadratic form. These facts also apply with any positive least weight.

We use primed notation for the second group. A \emph{bilipschitz} map in this proof is
onto and satisfies $L^{-1}d(x,y)\le d'(F(x),F(y))\le Ld(x,y)$ for some finite $L$. A
quasi-isometric embedding satisfies the same two inequalities with an additional $-C$ on
the lower bound and $+C$ on the upper bound. A quasi-isometry is such an embedding whose
image is within bounded distance of every target point, uniformly.

The existence of a bilipschitz equivalence is independent of the
particular gauges, since any continuous proper symmetric left-invariant
homogeneous quasidistances inducing the group topologies are comparable
to the gauges above by compactness of the unit sphere. The values of
the two bounds, however, depend on the gauges. In the following theorem,
$d$ and $d'$ may be any continuous proper symmetric left-invariant
homogeneous quasidistances inducing the given group topologies.

\begin{boundarythm}
Let $D,D'$ have strictly positive real spectra. Suppose $F:N\to N'$ is
onto and, for some $0<\alpha\le\beta<\infty$,
\[
 \alpha d(x,y)\le d'(F(x),F(y))\le\beta d(x,y).
\]
There is a Lie group isomorphism $\Phi:N\to N'$ with
$\Phi\delta_r=\delta'_r\Phi$ for all $r>0$. If the closed unit balls at
the identity in both groups have convex logarithms, $\Phi$ can be chosen
to satisfy the same inequalities with the same $\alpha,\beta$.
It suffices that every connected component of each section of either
logarithmic unit ball parallel to the center of a proper
dilation-invariant ideal be convex. In fact only the ideals in the
following flag need be tested. Start at zero and, in the quotient
by the current ideal, take the ideal generated by the entire eigenspace
of least weight. Its preimage is the next ideal. Stop at the full algebra.
\end{boundarythm}

For the Euclidean gauges above, homogeneity thus reduces the search
for the best bounds to two inclusions between ellipsoids under a
linear map preserving brackets and intertwining the derivations.
No rescaling of time is allowed here. The condition on sections
also covers nonconvex balls. On the abelian plane of weights $1,2$
the only nonzero proper invariant ideals are the axes, and the flag
uses just the horizontal axis. The unit ball
of $|x|+|y|^{1/2}$ has interval sections parallel to both, yet excludes
the midpoint of $(1,0)$ and $(0,1)$. Proposition~\ref{prop:loss}
shows why some restriction on the gauges is needed for control of
the bounds. Conversely, if every proper flag term has center of
dimension at most one, the condition on components is automatic
since connected subsets of a line are intervals.

\section{From a quasi-isometry to a boundary map}\label{sec:boundary}

We give a cone argument that also covers a quasi-isometry moving the upper endpoint. The
conclusion will be a homeomorphism $f:N\to N'$ satisfying the relative displacement
bound \eqref{eq:10}. Constants may change from line to line and depend on the groups,
gauges and quasi-isometry bounds.

\subsection{Discrete heights}

Two vertical lines over $x\ne y$ can be joined by a single
horizontal edge as soon as the height reaches $\log d(x,y)$.
To make this comparison precise, we work on the graph with vertices
$(x,n)\in N\times\mathbb Z$. Vertical edges join successive levels
over $x$, and horizontal edges at level $n$ join the vertices over
$x,y$ when $d(x,y)\le e^n$. All edges have length one. We denote
the resulting distance on vertices by $d_c$.

The inclusion of the graph at integer heights in the Lie group is
a quasi-isometry. Indeed, left translation and compactness of the
closed unit ball give a uniform bound on the Riemannian distance
between adjacent vertices. Rounding a real height moves a point a
bounded distance. If two rounded points are at bounded Riemannian
distance, their relative coordinates lie in a compact set by
completeness and properness. Their heights thus differ by a bounded
amount and $e^{-n}d(x,y)$ is bounded. After climbing a bounded number
of levels we can cross in one edge. Subdivision of a Riemannian path
into unit pieces now gives the other inequality.

With $\log 0=-\infty$, set
\[
  \Delta((x,n),(y,m))=2\max(n,m,\log d(x,y))-n-m .
\]
Then
\begin{equation}\label{eq:3}
  |d_c-\Delta|\le C.
\end{equation}
Going up to the rounded maximum, crossing and descending proves the upper bound. For the
lower bound let $H$ be a path's maximum height and $k$ its number of horizontal edges.
Its length is at least $2H-n-m+k$. For $k\ge1$, bisecting a chain repeatedly in
\eqref{eq:1} bounds $d(x,y)$ by $K^{\lceil\log_2 k\rceil} e^H$. The possible excess of
$2\log d(x,y)$ above $2H$ is at most $C_1+C_2\log k\le k+C_3$. The case $k=0$ is
immediate. Notice that $\Delta$ is continuous in the product topology and its bounded
balls have compact closure in that topology.

\subsection{Tracking a vertical line}

The key point is that a long subinterval cannot have both ends close in height to its
highest point. This will allow us to follow both ends of a vertical line without any
assumption on their images.

For a quasi-isometric embedding of an integer interval write its vertices as
$p_i=(x_i,h_i)$. There are constants $B,A$ with
\begin{equation}\label{eq:4}
  |h_{i+1}-h_i|\le B,\quad d(x_i,x_{i+1})\le B e^{h_i},\quad
 j-i\le A\Delta(p_i,p_j)+A\quad (i<j).
\end{equation}
Enlarge $B$ so the edge bound also works in reverse. For $H=\max_{[i,j]} h$ and
$l=j-i\ge1$, the same bisection bound gives
\begin{equation}\label{eq:5}
  l\le C(2H-h_i-h_j+1+\log(l+1)).
\end{equation}
Consequently any interval with both endpoint heights within $B$ of its maximum has
bounded length.

If $i\le j\le p$ and $h_p$ is maximal on $[i,p]$, then $\max_{[i,j]}h\le h_j+C$. To see
this, take $k$ realizing the maximum on $[i,j]$ and let $l\ge j$ be the first index with
$h_l\ge h_k$. On $[k,l]$ the endpoints are both within $B$ of its maximum. Its bounded
length controls $h_k-h_j$ by \eqref{eq:4}. Applying \eqref{eq:5} on $[i,j]$ and
absorbing the logarithm gives
\begin{equation}\label{eq:6}
  h_j-h_i\ge a(j-i)-C \qquad (a>0).
\end{equation}
Reading the interval backwards gives the corresponding estimate after a peak. On a ray
with heights unbounded above, later peaks give \eqref{eq:6} on every subinterval. On a
ray bounded above an integer maximum is attained, and after it the heights decrease at
least linearly up to additive error. The coordinates then converge to some $x_\infty$
with
\begin{equation}\label{eq:7}
  d(x_i,x_\infty)\le C e^{h_i}
\end{equation}
on the descending part. To see the summation in \eqref{eq:7}, group the tail in blocks
of length $M$ with $Ke^{-aM}<1/2$. Block displacements are bounded by $C_M
e^{h_i}e^{-ajM}$ for block number $j$, by \eqref{eq:4}, \eqref{eq:6} reversed and
bisection. Apply \eqref{eq:1} from the last block backwards for any finite tail,
including a final partial block. The resulting upper bound is at most $K C_M
e^{h_i}\sup_{j\ge0}(Ke^{-aM})^j$. This proves the Cauchy estimate and properness gives
the limit. The same argument backwards applies to a line satisfying \eqref{eq:6}
everywhere, giving \eqref{eq:7} at every index for the limit at $-\infty$.

An upward ray with unbounded heights stays within bounded distance of a vertical upward
ray, with the bound allowed to depend on its starting point. Indeed the backward block
estimate bounds the distance in $N$ to its initial coordinate by $C e^{h_i}$, and
heights skip only bounded gaps. In particular any two such rays have pairs of points
arbitrarily far out at bounded distance. The same holds for descending rays with the
same limiting coordinate by \eqref{eq:7}.

If exactly one nilpotent group is trivial, the nontrivial graph has three rays (one up,
two down at distinct coordinates) whose distinct tails separate by \eqref{eq:3}. Their
images cannot have this property on the integer line by the ray analysis. We may use a
coarse inverse here and below, obtained by selecting uniformly close preimages. If both
groups are trivial, the conclusion is immediate.

\subsection{Choosing the upper endpoint}

We seek a quasi-isometry carrying the upper endpoint to the upper
endpoint. Starting with any quasi-isometry $P$ of the graphs, we
obtain one as a limit of translates. Indeed, of two
downward vertical rays with distinct coordinates at least one has a
descending image tail, by \eqref{eq:3} and the preceding ray analysis.
Along that tail we translate the corresponding source point and
its image to $(e,0)$ in their respective graphs. At $(x,n)$ the
change of coordinates is the graph isometry
$(y,m)\mapsto(\delta_{e^{-n}}(x^{-1}y),m-n)$.
In the new coordinates increasing source height runs backwards along the chosen tail. On
every fixed finite interval of the vertical line through the new origin the image
heights now satisfy \eqref{eq:6} for all sufficiently late centers.

The graph need not be locally finite, but a countable set of vertices
suffices for the pointed limit. At each integer height we select a
countable dense set of horizontal coordinates containing $e$.
Their union over the levels is a one-net $S$ in the source graph.
By \eqref{eq:3} the images of each $p\in S$ under the centered maps
$P_j$ lie in a fixed compact set for the product topology. A diagonal
subsequence converges pointwise on $S$ to a map which we again
denote by $P$. The uniform inequalities
\[
  L^{-1}\Delta(p,q)-C\le
  \Delta'(P_j(p),P_j(q))\le L\Delta(p,q)+C
\]
pass to the limit by continuity.

For coarse surjectivity, let $y$ be any target vertex and $p_j$
approximate preimages of $y$ under $P_j$ with a uniform error. As
$P_j(e,0)=(e,0)$, the $p_j$ stay in a bounded graph ball and
have a cluster point $p$ in the product topology. By density at the
height of $p$ there is a $q\in S$ with $\Delta(p,q)<1$. Along a
subsequence depending on $y$ we have $\Delta(p_j,q)<1$ eventually.
By the upper inequality and \eqref{eq:3}, $\Delta'(P_j(q),y)$ is
bounded independently of $y$, so the same holds for $\Delta'(P(q),y)$.
We extend $P$ by composing with a retraction to $S$ moving each
vertex at most one edge. This gives a quasi-isometry on the entire
graph. The vertical line at $e$ is in $S$,
so \eqref{eq:6} holds there for its image heights and its upper ray goes
upwards. We use this $P$ henceforth.

All upward vertical rays eventually stay at bounded distance from the one through the
origin, so \eqref{eq:6} holds on each entire image line by taking later peaks. Write
$H_x(n)$ for the height of $P(x,n)$. We have
\begin{equation}\label{eq:8}
  \begin{gathered}
   a(j-i)-C\le H_x(j)-H_x(i)\le B(j-i)\quad(j\ge i),\\
   d_c'\big(P(x,n),(f(x),H_x(n))\big)\le C.
  \end{gathered}
\end{equation}
Here $f(x)$ is the limiting coordinate at $-\infty$ from \eqref{eq:7}. Each height
function comes within $B$ of every integer. A coarse inverse sends an upper ray upwards
since the image of the upper ray through the origin tracks an upper ray with bounded
gaps. Write $f_*$ for the boundary map of this coarse inverse. To check $f_*f(x)=x$,
apply the inverse to the pair of vertices in \eqref{eq:8} as $n\to-\infty$. The first
image stays a bounded distance from $(x,n)$ and the second tracks the line over
$f_*f(x)$ at heights tending to $-\infty$. By \eqref{eq:3} two such descending sequences
at bounded distance have the same limiting coordinate. Interchanging the maps gives
$ff_*=\mathrm{Id}$.

For $x\ne y$ set $m=\lceil\log d(x,y)\rceil$. We claim
\begin{equation}\label{eq:9}
  \big|\log d'(f(x),f(y))-H_x(m)\big|\le C.
\end{equation}
The edge at level $m$ and the tracking estimate \eqref{eq:8} give
the upper bound. For the reverse inequality let
$m'=\lceil\log d'(f(x),f(y))\rceil$. The bounded gaps in the image
heights give indices $i,j$ for which $H_x(i)$ and $H_y(j)$ are
each within $B$ of $m'$. The edge at level $m'$ now puts $P(x,i)$
and $P(y,j)$ a bounded distance apart, hence also their preimages.
Thus \eqref{eq:3} gives $m\le i+C$, and \eqref{eq:8} gives $H_x(m)\le m'+C$.

As $y\to x$, the height $m$ tends to $-\infty$, and so does $H_x(m)$ by \eqref{eq:8}.
Thus $f$ is continuous, and the same argument applies to its inverse. For $0<d(x,y)\le
d(x,z)$ put $n=\lceil\log d(x,z)\rceil$. The log ratio of the two image distances is at
most $H_x(m)-H_x(n)+O(1)\le -a(n-m)+O(1)$ by \eqref{eq:8}--\eqref{eq:9}. Thus
\begin{equation}\label{eq:10}
  \frac{d'(f(x),f(y))}{d'(f(x),f(z))}
 \le C\left(\frac{d(x,y)}{d(x,z)}\right)^a .
\end{equation}
The coarse inverse enjoys the same conclusions. This is all the
boundary control we require.

\section{A bilipschitz limit at a density point}\label{sec:density}

A bound on relative distances still permits the local scale to depend on the base point.
Our aim is to find one point where rescaling the source and target by the same factor
gives a nondegenerate limit. We do this by comparing image volumes with a displacement
in a direction of least weight.

\begin{proposition}[Normalized boundary scales]\label{prop:scale}
Let $N,N'$ be nontrivial with least weights one. Suppose a
homeomorphism $f:N\to N'$ and its inverse satisfy \eqref{eq:10}.
The traces and the largest Jordan block sizes at weight one agree.
If the common trace exceeds one, some rescalings about a single
point, using the same scales in source and target, converge locally
uniformly to a bilipschitz equivalence.
\end{proposition}

We prove the proposition in the remainder of this section.

Let $\mu,\mu'$ be Haar measures and $\nu(E)=\mu'(f(E))$. Write
\[
  L_r(x)=\max_{d(x,y)\le r}d'(f(x),f(y)).
\]
There is a uniform $C$ such that
\begin{equation}\label{eq:11}
  \begin{gathered}
   B'(f(x),L_r(x)/C)\subset f(B(x,r))\subset
 \overline B'(f(x),L_r(x)),\\
   L_r(x)^{Q'}\asymp \nu(B(x,r)).
  \end{gathered}
\end{equation}
Indeed \eqref{eq:10} compares every point of the closed ball with every point outside
the open ball, and $f$ is onto. The notation $\asymp$ means two inequalities with fixed
positive multipliers. For any compact set $E$ and $0<r<1$, Fubini and \eqref{eq:1} give
\begin{equation}\label{eq:12}
  \int_E L_r^{Q'}\,d\mu\le C_E r^Q.
\end{equation}
In fact $L_r$ is continuous, since the maximum is taken over translates of a fixed
compact ball. For $E_1$ a fixed compact enlargement containing all the balls in
question,
\[
  \int_E \nu(B(x,r))\,d\mu(x)
   =\int_{E_1}\mu(E\cap B(y,r))\,d\nu(y)
   \le b r^Q\nu(E_1).
\]

Let $p$ be the largest integer with $J^p V_1\ne0$, and define $p'$ similarly. For $u$ small,
\begin{equation}\label{eq:13}
  \|\log u\|\le C |u|_D\big(1+\big|\log(|u|_D)\big|\big)^p.
\end{equation}
Indeed, set $r=|u|_D$ and write $\log u=\delta_r v$ with $\|v\|=1$. On $V_a$ the
dilation is $r^a\sum_{j\ge0}(\log r)^j J^j/j!$, a finite sum. On every higher weight,
the extra positive power of $r$ absorbs every logarithm. For $X\in V_1$ of norm one with
$J^p X\ne0$, put $u_r=\exp(\delta_r X)$, $b_r=r|\log r|^p$. Then
\begin{equation}\label{eq:14}
  \log u_r / b_r\longrightarrow Y=(-1)^p J^p X/p!\ne0.
\end{equation}

\subsection{The displacement estimate}

The edge $u_r$ tests both the trace and the largest block at weight
one. We shall see that $Q=Q'$, $p=p'$, and, when $Q>1$, that $\nu$
has a nonzero absolutely continuous part. In a fixed basis write
$v(x)=\log f(x)$. On compact sets, \eqref{eq:13} in the target
and smooth multiplication give
\begin{equation}\label{eq:15}
  \|v(xu_r)-v(x)\|\le C_E L_r(x)(1+|\log L_r(x)|)^{p'}.
\end{equation}
Indeed $L_r$ tends uniformly to zero there and $s(1+|\log s|)^{p'}$ is increasing for
sufficiently small $s>0$.

The logarithm in this estimate is harmless where $L_r\ge r^2$,
since $|\log L_r|\le 2|\log r|$ there for small $r$. Below the
cutoff $L_r=r^2$, monotonicity gives the remaining term in
\[
 \int_E\|v(xu_r)-v(x)\|\,d\mu(x)
 \le C_E (1+|\log r|)^{p'}
          \left(r^2+\int_E L_r\,d\mu\right).
\]
By H\"older and \eqref{eq:12}, $\int_E L_r\,d\mu=O_E(r^{Q/Q'})$.
Consequently the left side is $o(b_r)$ if $Q>Q'$, or if $Q=Q'$
and $p>p'$.

This is impossible. Testing the differences divided by $b_r$ against a smooth compactly
supported function $\psi$, right invariance changes the integral to
\[
  \int v(x)\frac{\psi(xu_r^{-1})-\psi(x)}{b_r}\,d\mu(x)
 \longrightarrow -\int v(x)Y^L\psi(x)\,d\mu(x),
\]
where the test-function quotients converge uniformly on a common compact support by
\eqref{eq:14}, and $Y^L$ has flow $x\mapsto x\exp(tY)$. Thus $Y^Lv=0$ distributionally.
Equivalently the integral of $v$ against every translate of $\psi$ by this flow is
independent of $t$, by differentiating that integral. Continuity gives
$v(x\exp(tY))=v(x)$, contradicting injectivity. Interchanging the groups proves the two
equalities. If $Q=1$, both normalized algebras are one-dimensional with derivation $1$,
so they admit a bilipschitz linear identification. Henceforth we assume $Q>1$.

\subsection{Differentiation of the image measure}

We record the differentiation fact used here and later. For a locally finite positive
measure $\sigma=g\mu+\sigma_s$ with $\sigma_s\perp\mu$, at $\mu$-almost every $x$,
\begin{equation}\label{eq:16}
  \int_{B(x,r)} |g(y)-g(x)|\,d\mu(y)+\sigma_s(B(x,r))=o(r^Q).
\end{equation}
To see this, fix a compact region and restrict radii to at most one. For a locally
finite positive measure $\tau$, the set of centers in this region for which some ball
satisfies $\tau(B)/\mu(B)>t>0$ has $\mu$-measure at most $C\tau(E_1)/t$, with $E_1$ a
fixed compact enlargement. Cover a compact subset by finitely many witnessing balls and
select disjoint balls greedily in decreasing radius. Each discarded ball is contained in
a ball of at most $2K^2$ times the selected radius about an intersecting selected center
by \eqref{eq:1}. Summing and using inner regularity proves the estimate (one can use
rational radii by approximation from below). Approximate $g$ in local $L^1$ by
continuous functions and apply the estimate to the absolute error, together with
Chebyshev's inequality at the center. This gives the first assertion. For the singular
part retain all but arbitrarily small mass on a compact null set inside the enlargement.
Off that set the retained mass vanishes on small balls, and the estimate handles the
remainder. Exhaustion gives \eqref{eq:16}.

Apply this to $\nu$. If $\nu$ were singular, \eqref{eq:11} and \eqref{eq:16} would imply
$L_r/r\to0$ almost everywhere. By \eqref{eq:12} this family is bounded in local $L^Q$.
Since $Q>1$, the family is uniformly integrable on compact sets and converges there to
zero in $L^1$. Thus $\int_E L_r\,d\mu=o(r)$ and the same cutoff
estimate gives $o(b_r)$ since $p'=p$.
This yields the same contradiction. In particular there exists $x_0$ satisfying
\eqref{eq:16} for $\nu$ with density $0<\theta=g(x_0)<\infty$.

\subsection{Rescaling at the density point}

Since $Q=Q'$, the same change of scale in both groups cancels
the volume factor $r^Q$. The density at $x_0$ then controls even
balls whose centers move a distance of order $r$ from $x_0$.
Consider the maps
\[
  F_r(u)=\delta'_{1/r}\big(f(x_0)^{-1} f(x_0\delta_r u)\big).
\]
For any fixed $0<R<\infty$, \eqref{eq:16} gives total variation error $o(r^Q)$ between
$\nu$ and $\theta\mu$ on $B(x_0,Rr)$. For fixed $u$ and $s>0$ this applies to the ball
with center $x_0\delta_r u$ and radius $rs$ by \eqref{eq:1}, taking $R>K\max(|u|_D,s)$.
Since $Q'=Q$, we obtain
\begin{equation}\label{eq:17}
  \mu'(F_r B(u,s))=r^{-Q}\nu(B(x_0\delta_r u,rs))\longrightarrow \theta b\,s^Q .
\end{equation}
The maps $F_r$ still satisfy \eqref{eq:10}--\eqref{eq:11} with the same comparison
constants. Their images of any fixed ball about the identity are uniformly bounded for
small $r$ by \eqref{eq:17}, and for each fixed large radius $R$ contain the target ball
of radius $c_0 R$ for sufficiently small $r$, where $c_0>0$ is independent of $R$. They
are locally equicontinuous by \eqref{eq:10}, comparing each close pair with a point at
unit distance from the first point. On compact sets the gauges and Euclidean coordinates
give the same uniformity. Properness, compact exhaustion and Arzel\`a--Ascoli give a
locally uniform subsequential limit $F$. Given a target point, choose $R$ so that it
lies in $B'(e,c_0R)$. Its preimages for small $r$ lie in the compact closed source ball
of radius $R$. Taking a cluster point proves surjectivity of $F$.

For every $u\ne v$ take $s=d(u,v)$. By \eqref{eq:10} the displacement of $v$ from $u$
under $F_r$ is comparable to the maximum displacement on the closed ball of radius $s$.
Equations \eqref{eq:11} and \eqref{eq:17} therefore give
\[
  c_1 d(u,v)\le d'(F(u),F(v))\le c_2 d(u,v)
\]
with constants independent of the pair. The bilipschitz map $F$ fixes
the identity. Its construction required no prior knowledge of the
Jordan data or of an invariant foliation. This proves
Proposition~\ref{prop:scale}.

For the two five-dimensional groups in the Introduction the trace
is six and both blocks at weight one have size one. These numerical
invariants give no information about the term $\varepsilon Z$ in
$D_\varepsilon T$. We shall use the map $F$ itself to recover it.

\section{Exact increments along one eigenline}\label{sec:line}

For the shear in the Introduction the horizontal increments are
independent of the base point, although every rescaling about the
origin reproduces the shear. We seek such increments along an
eigenline of least weight. In the presence of Jordan blocks we
must first obtain ordinary Lipschitz control of the projection
onto the corresponding generalized eigenspace.

We work with the inherited scales, so the least weight may change
upon passage to a quotient. For a map $F$ write
\begin{equation}\label{eq:18}
  T_gF(x)=F(g)^{-1}F(gx),\qquad
 \mathcal D_r F(x)=\delta'_{1/r}F(\delta_r x).
\end{equation}
Then $T_h(T_gF)=T_{gh}F$. If $F(e)=e$, the identity $T_gF=F$ means that $F$ intertwines
left translation by $g$ with left translation by $F(g)$. Both operations in
\eqref{eq:18} preserve the bilipschitz constant. Identity-preserving maps with a common
such bound are sequentially compact for locally uniform convergence, by properness and
equicontinuity, applying the same argument to their inverses.

\begin{lemma}[One eigenline]\label{lem:line}
Suppose two nontrivial groups with the gauges of Section~\ref{sec:scales} admit a
bilipschitz map $F$. Their least weights coincide, say at $w$. For any nonzero
eigenvector $X$ of weight $w$, there exist $g$, a sequence $r_j\downarrow0$, a nonzero
target eigenvector $Y$ of weight $w$ and a limit $P$ of $\mathcal D_{r_j}T_gF$ such that
\begin{equation}\label{eq:19}
  P(x\exp(tX))=P(x)\exp(tY)\quad\text{for every }x,t .
\end{equation}
\end{lemma}

\begin{proof}
A left translation allows us to assume $F(e)=e$ without changing any of the normalized
maps $T_gF$. Let $w$ denote the least source weight and choose $X\ne0$ with $DX=wX$.
Along $x\exp(tX)$ an increment of parameter $s$ has distance $C|s|^{1/w}$. In the target
log displacement, the component of weight $a$ is
\begin{equation}\label{eq:20}
  O\big(|s|^{a/w}(1+\big|\log(|s|)\big|)^M\big)
\end{equation}
for some fixed $M$, uniformly in $x,t$ for $0<|s|\le1$. This follows by applying
$\delta'_{|s|^{-1/w}}$ to the displacement, which puts it in a fixed compact set. If the
target minimum exceeds $w$, all components are $o(|s|)$, so partitioning a fixed
interval forces the image to be constant. One may sum in a smooth chart on the compact
arc, where multiplication by a small log increment costs at most a constant times its
norm. Applying the same argument to the inverse proves equality of the minima.

Let $\pi'$ be the projection of the target logarithm onto $V'_w$. This is an additive
group homomorphism since every bracket has higher weight. For any fixed interval of
length $l>0$ let $v$ be the projected image displacement. Divide into $n$ equal edges
with projected displacements $v_i$, so $v=\sum_i v_i$. The compact-set bound just used
gives $\|e^{-(\log(l/n))J'/w}v_i\|\le C l/n$ individually. Equal subdivision gives the
\emph{same matrix on every edge}. We can therefore sum the vectors before estimating the
norm, obtaining
\begin{equation}\label{eq:21}
  \big\|\exp\big(-w^{-1}\log(l/n)J'\big)v\big\|\le C l .
\end{equation}
The vector $\exp(tJ')v$ is polynomial in $t$, and the values $t=-w^{-1}\log(l/n)$ tend
to infinity. Boundedness along this sequence forces the polynomial to be constant. Hence
$J'v=0$ and $\|v\|\le Cl$. Thus $\pi'F$ is Lipschitz on every such line in its ordinary
parameter, and its almost everywhere directional derivative $b(x)$ lies in $\ker J'\cap
V'_w$. This is a bounded measurable field, defined almost everywhere by one-dimensional
differentiation and Fubini in flow boxes. In particular along the lines the fundamental
theorem of calculus holds, with the directional derivative wherever it exists.

Choose a Lebesgue point $g$ of $b$ as in \eqref{eq:16} and a subsequence giving a limit
$P$ in \eqref{eq:18}. For each fixed $t$, the projected displacement of $\mathcal D_r
T_gF$ from $x$ to $x\exp(tX)$ is, for almost every $x$,
\begin{equation}\label{eq:22}
  \int_0^t b\big(g\delta_r(x\exp(sX))\big)\,ds .
\end{equation}
Indeed $\delta_r\exp(sX)=\exp(r^w sX)$. The change of parameter contributes $r^w$ to the
integral of the derivative. On the target projection $\delta'_{1/r}$ contributes
$r^{-w}\exp(-(\log r)J')$, and the exponential fixes the integrand by \eqref{eq:21}. The
integrals converge to $t b(g)$ in local $L^1$ as functions of $x$. For $x$ in a compact
set and $s$ between $0$ and $t$, the points $x\exp(sX)$ lie in one fixed ball $B(e,R)$.
Right translation preserves measure and $\delta_r$ has Jacobian $r^Q$, where $Q$ is the
trace on the current domain. The integrated error is at most
\[
  |t|r^{-Q}\int_{B(g,Rr)}\|b(z)-b(g)\|\,d\mu(z)=o(1)
\]
by \eqref{eq:16} applied componentwise. Local uniform convergence and continuity imply
that the projected increment of $P$ is exactly $tY$, $Y=b(g)$, for every $x$. The
subsequence was chosen before fixing $t$, so this holds for all $t$.

For $P$ itself the higher components in \eqref{eq:20} are $o(|s|)$, uniformly. Thus on
each line the image curve has ordinary left logarithmic velocity $Y$ everywhere. In
local coordinates its derivative is $(dL_{P(x\exp(tX))})_eY$, where $L$ denotes left
multiplication. Uniqueness for this smooth vector field gives \eqref{eq:19}, and
injectivity gives $Y\ne0$.
\end{proof}

In fact, take a basis of the least eigenspace and intersect the
full-measure sets of Lebesgue points of the corresponding fields.
At each point of this intersection \eqref{eq:19} holds simultaneously
for all basis vectors in \emph{every} subsequential limit, with
the same vectors $Y$ for all these limits. Only genuine eigenvectors
are used here. A Jordan chain can pass through several quotients.

\section{From right increments to left translations}\label{sec:periods}

The line in Lemma~\ref{lem:line} need not be normal. To take a quotient we must control
the ideal it generates. We first do this for periods, where conjugating a small
increment by a period leaves its effect on the function uniformly small.

We use the left uniformity on each group. For a vector-valued function $W$ uniform
continuity means $W(xb)-W(x)\to 0$ uniformly in $x$ as $b\to e$. For a group-valued map
$P$ the corresponding condition is $P(x)^{-1}P(xb)\to e$ uniformly in $x$.

\begin{lemma}[Right periods]\label{lem:period}
On any finite-dimensional simply connected nilpotent real Lie group $N$,
let $W$ be a uniformly continuous function into a finite-dimensional vector space.
Its right periods form a closed normal subgroup of $N$. In particular, if
$W(x\exp(tX))=W(x)$ for every $x,t$, then the same holds for right multiplication by
every member of $I$, the connected subgroup of the Lie ideal generated by $X$.
\end{lemma}

\begin{proof}
Continuity makes the subgroup $S_0$ of right periods closed.
We prove normality by induction on $\dim N$. If $S_0$ is central
there is nothing to prove. Otherwise let $a=\exp U\in S_0$ be
noncentral.
Choose $V$ with $[U,V]\ne0$ and let $k$ be maximal with
$Z=(\operatorname{ad}U)^k V\ne0$. For each $t\in\mathbb R$ put
$b_n=\exp(tn^{-k}V)$. Then $b_n\to e$ and
\[
 a^n b_n a^{-n}
 =\exp\left(t\sum_{j=0}^{k}\frac{n^{j-k}}{j!}
                  (\operatorname{ad}U)^j V\right)
 \longrightarrow\exp(tZ/k!).
\]
For every $x$,
\[
 W(xa^n b_n a^{-n})-W(x)=W(xa^n b_n)-W(xa^n)\longrightarrow0
\]
by uniform continuity. Thus $\exp(\mathbb R Z)\subset S_0$.

If this line is not central, repeat with $U$ replaced by $Z$. Each
repetition goes strictly deeper in the lower central series, since
$U\in\mathfrak n^j$ implies $Z\in\mathfrak n^{j+1}$, where
$\mathfrak n^1=\mathfrak n$ and
$\mathfrak n^{j+1}=[\mathfrak n,\mathfrak n^j]$. We obtain a central
line $C\subset S_0$. In exponential coordinates $N/C$ is again
simply connected and nilpotent. No invariance of $C$ under a flow is
needed. The function $W$ descends to $N/C$ and remains uniformly
continuous since the quotient map is open. Its period subgroup
is precisely $S_0/C$, normal by induction. This proves the assertion,
since a closed normal subgroup containing $\exp(\mathbb R X)$ has
Lie algebra containing the ideal generated by $X$.
\end{proof}

\begin{lemma}[Left translations]\label{lem:left}
Let $P:N\to M$ be identity-preserving and uniformly continuous for the left
uniformities, with $M$ simply connected nilpotent. Suppose for every $u\in
U=\exp(\mathbb R X)$ that
\[
  P(xu)=P(x)P(u)\quad\text{for every }x.
\]
Then $T_iP=P$ for all $i\in I$ as in Lemma~\ref{lem:period}.
\end{lemma}

\begin{proof}
To compare $T_uP$ with $P$ for $u\in U$, we would like to apply
the period lemma to their difference. This is possible as soon as
the two maps agree modulo the center. We therefore prove $T_uP=P$
for all $u\in U$ by induction on the nilpotency step of $M$.
If $M$ is abelian, agreement modulo the center is automatic. In
higher step it follows by applying the induction hypothesis to
the projection of $P$ to $M/Z(M)$. Thus for fixed $u\in U$ we have
\[
  T_uP(x)=P(x)\exp W(x),\qquad W(x)\in\operatorname{Lie} Z(M).
\]
The function $W$ is uniformly continuous. In fact, writing $\partial_b
P(x)=P(x)^{-1}P(xb)$, centrality gives
\[
  \exp(W(xb)-W(x))=\big(\partial_b P(x)\big)^{-1}\partial_b(T_uP)(x).
\]
Both displacements tend uniformly to $e$ as $b\to e$. Both maps have the same right
increment $P(v)$ along every $v\in U$, so $W(xv)=W(x)$. By Lemma~\ref{lem:period},
$W(xi)=W(x)$ for $i\in I$. In particular $W(ux)=W(x)$ because $x^{-1}ux\in I$.

Since $P|_U$ is a homomorphism, iterating $P(ux)=P(u)P(x)\exp W(x)$ now gives
\[
  P(u^n)^{-1}P(u^n x)=P(x)\exp(nW(x)).
\]
For fixed $x$ the left side stays in a compact set. Indeed one can write $x$ as a fixed
finite product of small increments and use uniform continuity to put each target
increment in a compact neighborhood of the identity. Thus $W(x)=0$. This completes the
induction.

Every $T_gP$ satisfies the same right increment assumption on $U$. Applying what we just
proved gives $T_u(T_gP)=T_gP$, or $T_{gu}P=T_gP$. Applying $T_{g^{-1}}$ to both sides
yields $T_{gug^{-1}}P=P$. The closed subgroup of elements fixing $P$ therefore contains
the connected normal closure of $U$, which is $I$. To see the last identification, the
span of $\operatorname{Ad}_g X$ over all $g$ is the smallest invariant linear subspace
containing $X$, hence the ideal generated by $X$.
\end{proof}

\section{The action on a normal subgroup}\label{sec:fibers}

Section~\ref{sec:periods} gave left equivariance on a normal
subgroup starting from right increments on a line. We now recover
the right increments on the whole subgroup. The distinction matters
when we change the base point, since this conjugates the elements of
the subgroup. The same argument determines the action of the
dilations there, including their unipotent parts.

\begin{lemma}[Fiber action]\label{lem:fiber}
Let $I$ be a connected $\delta$-invariant normal subgroup of $N$ and suppose $F:N\to N'$
is an identity-preserving bilipschitz map with
\begin{equation}\label{eq:23}
  T_iF=F\quad(i\in I).
\end{equation}
Then $\phi=F|_I$ is a dilation-equivariant isomorphism onto an
invariant closed normal subgroup $I'$. The right increments
$F(x)^{-1}F(xi)=\phi(i)$ are independent of $x$ for $i\in I$.
The quotient map has the same bilipschitz bounds, and all normalized
translates, rescalings and their limits retain the same action on $I$.
\end{lemma}

\begin{proof}
By \eqref{eq:23}, $\phi$ is a continuous injective homomorphism. For each $x\in
N$ the right increment map on $I$ is a homomorphism,
\begin{equation}\label{eq:24}
  \phi_x(i)=F(x)^{-1}F(xi)
   = F(x)^{-1}\phi(xix^{-1})F(x).
\end{equation}
Each $\phi_x$ is a bilipschitz embedding with the same bound as $F$.
These homomorphisms are smooth by the description of one-parameter
subgroups in exponential coordinates. Let $A_x$ be the Lie algebra
map of $\phi_x$ and $A=A_e$. We shall use the Lipschitz bound at
all scales to see that $A_x$ cannot vary with $x$.

\paragraph{A bounded family of linear maps.}
For any Lipschitz homomorphism between groups with our gauges, including one defined on
an invariant subgroup, the Lie algebra map $B$ satisfies
\begin{equation}\label{eq:25}
  \sup_{t\in\mathbb R}\big\|e^{-tD'} B e^{tD}\big\|_{\mathrm{op}}<\infty.
\end{equation}
Indeed, conjugating the homomorphism by the source dilation of ratio $e^t$ and the
target dilation of ratio $e^{-t}$ sends the unit ball into a fixed ball. In exponential
coordinates these rescaled homomorphisms are exactly the linear maps in \eqref{eq:25}.
The block from weight $a$ to weight $b$ equals
\[
  e^{(a-b)t} e^{-tJ'_b}B_{ba}e^{tJ_a}.
\]
The last three factors form a matrix polynomial. For $a\ne b$ boundedness at both ends
forces the block to vanish. For $a=b$ the polynomial is constant, so $J'_a
B_{aa}=B_{aa}J_a$. Consequently $BD=D'B$. The same argument applies on an invariant
subspace, since its generalized eigenspaces are the intersections with the ambient ones.

\paragraph{Compatibility with conjugation.}
Apply \eqref{eq:25} to $A_x$ and $A$. Differentiating \eqref{eq:24} gives
\[
 A_x=\operatorname{Ad}_{F(x)^{-1}}\,A\,\operatorname{Ad}_x|_{\operatorname{Lie} I}.
\]
Both $\operatorname{Ad}_x$ on $\operatorname{Lie} I$ and $\operatorname{Ad}_{F(x)^{-1}}$
on $\mathfrak n'$ add only terms of strictly higher weight to each input. Since $A$
preserves weights, the weight-$a$ component of $A_x v$ is $Av$ on weight $a$. Since
$A_x$ itself preserves weights, $A_x=A$ for every $x$. We have proved
\begin{equation}\label{eq:26}
  \begin{split}
 F(ix)&=\phi(i)F(x),\qquad F(xi)=F(x)\phi(i),\\
 \phi(xix^{-1})&=F(x)\phi(i)F(x)^{-1},\qquad
 \phi\delta_r=\delta'_r\phi .
 \end{split}
\end{equation}
In particular $I'=\exp(A(\operatorname{Lie} I))$ is closed, connected and dilation
invariant. Surjectivity of $F$ in the conjugation identity gives normality. The quotient
map $\bar F:N/I\to N'/I'$ is bilipschitz by \eqref{eq:2} and the exact right increment
rule. Every $T_gF$ and $\mathcal D_r F$ retains \eqref{eq:26} with the \emph{same}
$\phi$. For example,
\[
  \begin{gathered}
   T_gF(ix)=F(g)^{-1}\phi(gig^{-1})F(gx)=\phi(i)T_gF(x),\\
   \mathcal D_r F(ix)=\delta'_{1/r}\phi(\delta_r i)\,\mathcal D_r F(x).
  \end{gathered}
\]
Right increments follow in the same way. The identities pass to locally uniform limits.
\end{proof}

In the five-dimensional example the least eigenspace generates
the Heisenberg ideal. Once the fiber isomorphism has been obtained
there, it determines the image of $Z$ as the bracket of the images
of $X$ and $Y$. Changing the base point or the scale on the full
group leaves this image fixed.

\section{Lifting translations from a quotient}\label{sec:lift}

Suppose a normalized translate of $F$ agrees with $F$ on the
quotient. At each point the two values differ by an element of
$I'$, which may be nonabelian. The conjugation identity in
\eqref{eq:26} confines this difference to $Z(I')$. An element of
the ambient group can still act nontrivially on $Z(I')$ by
conjugation. Thus, to compare the shifts at the ends of an edge,
we must transport the first shift along the edge. With this
correction we can average logarithmic displacements in both
directions.

\begin{lemma}[Lifting lemma]\label{lem:lift}
In the setting of Section~\ref{sec:fibers}, assume \eqref{eq:23} and let $I\subseteq
L\subseteq N$ be connected invariant normal subgroups. If
\begin{equation}\label{eq:27}
  T_{\bar k}\bar F=\bar F\quad (k\in L), \qquad \bar k=kI,
\end{equation}
there exists an identity-preserving bilipschitz map $G:N\to N'$ with the same $\bar F$,
satisfying \eqref{eq:26} with the same $\phi$, and $T_kG=G$ for all $k\in L$.
If $I$ is proper and the condition on components of sections in the
boundary theorem holds for $\operatorname{Lie}I$ and $\operatorname{Lie}I'$,
then $G$ retains both bounds of $F$ for those gauges.
\end{lemma}

\begin{proof}
The family $F_k=T_k F$, $k\in L$, consists of lifts of a single
map by \eqref{eq:27}. At each $x$ they all implement the same
conjugation on $I'$ by \eqref{eq:26}. Hence
\begin{equation}\label{eq:28}
  F_k(x)=F(x)\exp s_k(x),\qquad s_k(x)\in\mathfrak z=\operatorname{Lie} Z(I').
\end{equation}
Indeed $F(x)^{-1}F_k(x)$ belongs to $I'$ and centralizes $I'$. Exponentiation identifies
the additive space $\mathfrak z$ with $Z(I')$. Since $I'$ is normal and dilation
invariant, $\mathfrak z$ is invariant under target conjugations and dilations. Also
$s_k(e)=0$ and $s_k(xi)=s_k(x)$ by \eqref{eq:26}. The functions $s_k$ are jointly
continuous in $(k,x)$ and uniformly bounded in $k$ on compact sets of $x$, since $F_k$
fixes $e$ and the bilipschitz constants are uniform.

For a probability measure $\eta$ of compact support in $L$, set
\[
  s_\eta(x)=\int s_k(x)\,d\eta(k),\qquad G_\eta(x)=F(x)\exp s_\eta(x).
\]
The shift is constant on each fiber $xI$ and commutes with $\phi(I)$. Thus $G_\eta$ has
the same quotient, both fiber identities and the conjugation identity of $F$. It maps
each fiber bijectively to its prescribed fiber by right equivariance and the bijectivity
of $\phi:I\to I'$. Hence it is bijective.

\smallskip\noindent\emph{Displacements in both directions.}
For $a=F(x)^{-1}F(y)$ we have
\begin{equation}\label{eq:29}
  F_k(x)^{-1}F_k(y)=a\exp v_k,\qquad
 v_k=s_k(y)-\operatorname{Ad}_{a^{-1}}s_k(x).
\end{equation}
Moving the first shift past $a$ gives the adjoint term, which need
not be trivial. The same formula holds for $G_\eta$ with $v_k$
replaced by its average.

For fixed $a$, the map $v\mapsto\log(a\exp v)$ is affine on
$\mathfrak z$. Indeed $\mathfrak z$ is an abelian ideal, so every
BCH monomial containing $v$ twice vanishes. Thus
\begin{equation}\label{eq:30}
 \log\big(G_\eta(x)^{-1}G_\eta(y)\big)
   =\int\log\big(F_k(x)^{-1}F_k(y)\big)\,d\eta(k).
\end{equation}
The identical formula holds with all the maps replaced by their
inverses and the endpoints taken in $N'$. To see this, write
$A=d\phi_e$ and use right equivariance to obtain
\[
 \begin{aligned}
 F_k^{-1}(F(x))&=x\exp\big(-A^{-1}s_k(x)\big),\\
 G_\eta^{-1}(F(x))&=x\exp\big(-A^{-1}s_\eta(x)\big).
 \end{aligned}
\]
Here $A^{-1}\mathfrak z=\operatorname{Lie}Z(I)$ is an abelian ideal
of $\mathfrak n$. The second correction is the average of the first,
so the same BCH argument applies. Surjectivity of $F$ allows both
target endpoints to be prescribed independently.

Suppose the condition on sections holds for these ideals. If $I=N$ the shifts
vanish, so assume $I$ and hence $I'$ proper. Dilations preserve
the two centers and act linearly in logarithmic coordinates, so the
condition holds at every radius. All $F_k$ have the upper bound
$\beta$ of $F$. Thus the integrand in \eqref{eq:30} lies in the
logarithm of the closed target ball of radius $\beta d(x,y)$ about
$e$. By BCH it lies in $\log a+\mathfrak z$. As $k$ runs over
the connected group $L$ the integrand varies continuously, so its
whole range lies in one component of the section, even for a measure
with disconnected support. That component is closed and convex,
so it contains the average.
Applying the inverse formula with upper bound $1/\alpha$ gives the
lower bound $\alpha$ for $G_\eta$. In particular the gauges constructed
in Section~\ref{sec:scales} give uniform bilipschitz estimates.

\smallskip\noindent\emph{Translation invariance of the limit.}
To make the average invariant under normalized translations, we
need sets in $L$ which change little under right translation.
Let $\eta_R$ be normalized Haar measure on $E_R=\delta_R E$, where
$E$ is a compact neighborhood of $e$ in $L$ of positive finite
measure and boundary of measure zero. For each fixed $l\in L$,
\begin{equation}\label{eq:31}
  \frac{|E_R l\mathbin{\triangle} E_R|}{|E_R|}
 =\frac{|E\,\delta_{1/R}l\mathbin{\triangle}E|}{|E|}\longrightarrow 0 .
\end{equation}
Here volumes are computed in $L$. Contraction brings $\delta_{1/R}l$
to $e$, so the indicators converge off $\partial E$ and are supported
in a fixed compact set for $R\ge1$. This proves the limit by dominated
convergence. By the compactness following \eqref{eq:18},
$G_{\eta_R}$ has a locally uniform subsequential limit $G$ as
$R\to\infty$. The fiber identities, the quotient and all the
preceding bounds pass to this limit.

The reason for using right translates becomes apparent in
\eqref{eq:30} with $x=l$ and $y=lg$. The integrand is
$\log(T_l F_k(g))=\log F_{kl}(g)$. By the same affineness, now
at $F(g)$, $T_l G_{\eta_R}(g)$ is exactly
\begin{equation}\label{eq:32}
  F(g)\exp\left(\frac{1}{|E_R|}\int_{E_R} s_{kl}(g)\,dk\right).
\end{equation}
The average in \eqref{eq:32} differs from $s_{\eta_R}(g)$ by a quantity tending to zero
by \eqref{eq:31}, right invariance and boundedness of $s_k(g)$ in $k$. For every fixed
$l,g$ the same subsequence therefore gives $T_lG(g)=G(g)$. This proves the lemma.
\end{proof}

\section{Finite induction and the height factor}\label{sec:finish}

We can now enlarge the normal subgroup on which the map is
equivariant. The new directions come from the quotient, where the
least weight may have increased. Lifting the translations and
rescalings that produce them preserves the action already obtained
on the original groups. We return to the choice of height at the end.

\begin{proof}[Proof of the boundary theorem]
At a pair of corresponding terms $I,I'$ of the two flags we have
an identity-preserving bilipschitz map $F:N\to N'$ satisfying
\eqref{eq:26} with $\phi=F|_I$ an isomorphism onto $I'$.
Initially we translate $F$ on the left so that $F(e)=e$ and take
$I=\{e\}$, $I'=\{e\}$. The restriction $\phi$ will remain fixed
on $I$ as the two subgroups grow.

We use the Euclidean gauges of Section~\ref{sec:scales} and their
quotient gauges for the construction. Comparability makes $F$
bilipschitz for these gauges, and their convex logarithmic balls
give uniform bounds for the limits and averages. When the original
gauges satisfy the hypothesis on sections, we retain their two
bounds as well, on the full groups. We need no convexity assertion
about the projections of the original balls.

Suppose $I\ne N$. By \eqref{eq:23} and Lemma~\ref{lem:fiber},
the quotient map $\bar F$ is a bilipschitz equivalence
$N/I\to N'/I'$ between nontrivial groups. We apply
Lemma~\ref{lem:line} to $\bar F$ at a common Lebesgue point
for a basis of the least eigenspace $E$ in the
source quotient, as at the end of Section~\ref{sec:line}.
The resulting limit $\bar P$ satisfies \eqref{eq:19} along all
these lines. By Lemma~\ref{lem:left} and closedness of the stabilizer,
it intertwines left translations on their connected normal closure
$\bar L$. This subgroup is invariant under quotient dilations.
Its preimage $L$ in $N$ is a dilation-invariant normal subgroup
strictly containing $I$. It is connected, since in exponential
coordinates it is the linear preimage of the ideal of $\bar L$.

We must check that $\bar P(\bar L)$ gives precisely the next term
on the target side. Lemma~\ref{lem:fiber} applied to $\bar P$ on
$\bar L$ gives an injection of $E$ into the least target eigenspace.
Repeating the dimension comparison with $\bar F^{-1}$ gives equality
of dimensions. Thus the entire target eigenspace occurs. By the
conjugation identity \eqref{eq:26} and surjectivity of $\bar P$,
its normal closure is exactly $\bar P(\bar L)$.

To lift $\bar P$ we return to the sequence defining it. If $\bar g$
is the base point and $r_j$ are the scales of Lemma~\ref{lem:line},
any lift $g$ of $\bar g$ gives maps on $N$
\[
  P_j=\mathcal D_{r_j} T_gF.
\]
Their quotient maps are precisely the ones converging to $\bar P$.
By \eqref{eq:26} each $P_j$ restricts to $\phi$ on $I$ and
intertwines both left and right multiplication there. On a further
subsequence the $P_j$ converge locally uniformly on $N$ to a
bilipschitz map $P$. Its quotient is $\bar P$ by continuity of
the projections. Thus $P,I,L$ satisfy the hypotheses of
Lemma~\ref{lem:lift}. The lemma gives a bilipschitz map
$G:N\to N'$ fixed by every $T_k$, $k\in L$, still agreeing with
$\phi$ on $I$. Since $G$ takes each fiber onto a fiber, $G(L)$ is
the full preimage of $\bar P(\bar L)$. Lemma~\ref{lem:fiber} now
gives both identities for the enlarged pair of flag terms.

For the original gauges, left invariance and homogeneity preserve
both bounds under the translations and rescalings defining $P_j$.
They pass to $P$ by continuity. The section hypothesis for $I,I'$
then gives the same bounds for $G$ by \eqref{eq:30} and its inverse
formula.

The dimension of the source ideal increases strictly. After at most
$\dim N$ steps the map is fixed by every $T_x$, hence is a bijective
homomorphism $\Phi:N\to N'$. For $A=d\Phi_e$, the homomorphism
identity and \eqref{eq:25} give simultaneously
\begin{equation}\label{eq:33}
  A[X,Y]=[AX,AY]',\qquad A S=S'A,\qquad AJ=J'A.
\end{equation}
In the five-dimensional example the class of $T$ is an eigenvector
in both quotients by the Heisenberg ideal. On the full algebra the
nilpotent part of $D_1$ satisfies $JT=Z$, whereas that of $D_0$
is $J'=0$. An intertwining isomorphism from $D_1$ to $D_0$ would
therefore satisfy $AZ=J'AT=0$, which is impossible.

More generally, for each weight $a$ and $j\ge1$, $A$ identifies
the kernels of $J_a^j$ with the corresponding target kernels.
The difference of the nullities at $j$ and $j-1$ counts the
blocks of size at least $j$. Even when a bracket lies in the same
generalized eigenspace as an independent generator, \eqref{eq:33}
uses the same $A$ for both. This proves the boundary theorem.
\end{proof}

\paragraph{A bound for arbitrary gauges.}
A loss in the bounds can be estimated once for the whole induction.
For a homogeneous quasidistance $d$ let $C_d(r)$ be the convex hull
of the logarithm of the closed ball of radius $r$ about $e$, and let
\[
 \kappa_d=\max_{v\in C_d(1)}d(e,\exp v).
\]
For nontrivial groups we can always retain the bounds
$\alpha/\kappa_d$ and $\beta\kappa_{d'}$. Indeed, it suffices
throughout the induction that the logarithm of each forward
displacement belong to $C_{d'}(\beta d(x,y))$, with the corresponding
condition on the inverse using $C_d$ and $1/\alpha$. These compact
convex sets scale by the linear dilations. The conditions therefore
persist under translations, rescalings and limits (for inverses
use \eqref{eq:18} and compactness of preimages), and under averaging
by \eqref{eq:30} in both directions. At the end convert these
inclusions to bounds by homogeneity. The two factors thus enter
only once, independently of the number of lifts.

\begin{proof}[Proof of the main theorem]
Suppose \textup{(i)} holds. Section~\ref{sec:boundary} settles the
cases involving trivial nilpotent groups. Otherwise, after
normalization by the least eigenvalues $m_1,m_2$,
Section~\ref{sec:boundary} and Proposition~\ref{prop:scale} give
a bilipschitz equivalence, a linear one if the normalized trace is
one. Differentiating the intertwining relation of the boundary
theorem in these normalized coordinates gives
$A(D_1/m_1)=(D_2/m_2)A$. Thus $AD_1=cD_2A$ with $c=m_1/m_2$, proving \textup{(ii)}.
Comparison of spectra forces this value of $c$.

Conversely, given \textup{(ii)}, integrate $A$ to the isomorphism $\Phi=\exp\circ
A\circ\log$. Exponentiating the intertwining relation gives
$\Phi\circ\exp(tD_1)=\exp(ctD_2)\circ\Phi$ on the groups. Hence
\[
  (x,t)\longmapsto(\Phi(x),ct)
\]
is an isomorphism of the original semidirect products, proving \textup{(iii)}. Finally,
any Lie group isomorphism between groups with left-invariant Riemannian metrics is
bilipschitz, by bounding its differential and the inverse differential at the identity
and translating. This proves all implications.
\end{proof}

\subsection{Consequences}

The isomorphism can be required to agree with the given map to
first order along the least eigenspace. Write $H$ for the connected
subgroup generated by the eigenvectors of minimum weight.

\begin{corollary}[Prescribing the first directions]\label{cor:first}
For a bilipschitz equivalence $F$ of nontrivial groups as in the
boundary theorem, at almost every $g\in N$ one can choose an
isomorphism $\Phi_g$ as in that theorem so that
\[
  \lim_{r\downarrow0}(\mathcal D_r T_gF)|_H=\Phi_g|_H
\]
locally uniformly on $H$.
\end{corollary}

\begin{proof}
The restriction to $H$ is already determined by the first limit.
Indeed, at any common Lebesgue point $g$ as at the end of
Section~\ref{sec:line}, all subsequential limits $P$ on $N$ have
the same right increments along the chosen basis lines. By products
and continuity they agree on $H$.
By Lemma~\ref{lem:left}, $P$ intertwines left translations on the
normal closure of each line. The elements fixing $P$ under $T$ form
a closed subgroup, so this holds on the connected normal closure of
$H$. This is the first nonzero flag term. Its image is the first
target term by the same dimension comparison as in the induction.
Beginning the induction with $P$ and this normal subgroup therefore
gives an isomorphism $\Phi_g$ agreeing with $P$ there. Compactness
and uniqueness of the restriction give the full limit on $H$.
\end{proof}

\begin{corollary}[Positive measure]\label{cor:positive}
Suppose $\dim N\ge\dim N'$ or $\operatorname{tr}D\ge\operatorname{tr}D'$.
In the boundary theorem it suffices to have the two inequalities on
a Borel subset of positive Haar measure in $N$, with no surjectivity
assumption.
\end{corollary}

\begin{proof}
An injection into the trivial group forces the source to be
trivial here. Otherwise we may restrict the map to a compact set
$E$ of positive measure. Suppose first that $Q\ge Q'$. In this
case the inverse bound will give density points on both sides.
For a compact $K'\subset F(E)$ and a bounded open neighborhood
$O'$ of $K'$, we cover $K'$ by balls centered in $K'$ of radii
less than $\varepsilon$ and contained in $O'$. From a finite
subcover the selection argument for \eqref{eq:16} gives disjoint
balls whose fixed enlargements cover $K'$. The inverse bound yields
\[
 |F^{-1}(K')|\le C\sum_i r_i^Q
       \le C'\varepsilon^{Q-Q'}|O'|.
\]
Taking $K'=F(E)$ forces $Q=Q'$. By regularity the inverse carries
null sets to null sets. Choose $x\in E$ such that $x$ and $F(x)$
are density points of $E$ and $F(E)$, respectively.

If $Q<Q'$ and $\dim N\ge\dim N'$ we need only a density point
$x$ of $E$. In either case we translate the two base points to
the identity and dilate both sets by $1/r$. In every fixed ball
the volume of the source complement tends to zero as $r\downarrow0$,
by \eqref{eq:16}. The same holds on the target side in the
equal-trace case.

Along $r=1/j$ we can thus approximate a countable dense set in the
source by points of the rescaled sets. We consider these points
together with their images and, in the equal-trace case, also
approximate a countable dense set in the target and include the
corresponding preimages. By the two bounds at the identity each
sequence of pairs stays in a compact set. A diagonal subsequence
gives a relation with dense source projection and the same two
inequalities. Its closure is the graph of a bilipschitz embedding defined on $N$
with closed image, by completeness. This image is dense in the
equal-trace case. Under the dimension hypothesis, invariance of
domain in exponential coordinates first forces equality of dimensions
(otherwise include the target in a proper linear subspace of the
source), then makes the image open. In either case the map is onto,
so the boundary theorem applies.
\end{proof}

\begin{corollary}[Expanding flows]\label{cor:rot}
Allow eigenvalues with strictly positive real part. On each complex
generalized eigenspace of $D$ for $\lambda$, put
$D_{\rm r}=D-i\operatorname{Im}(\lambda)\mathrm{Id}$.
Then two such semidirect products are quasi-isometric precisely when
condition \textup{(ii)} holds for $(D_1)_{\rm r},(D_2)_{\rm r}$.
\end{corollary}

\begin{proof}
This is the usual reduction to real spectrum
\cite[Proposition~H1 and Theorem~B]{KLG}. Indeed $K=D-D_{\rm r}$
respects complex conjugation and is a derivation by the complex
version of the weight rule in Section~\ref{sec:scales}. It commutes
with $D_{\rm r}$ and generates a relatively compact group. Averaging
an inner product over its closure makes $e^{tK}$ orthogonal.
With the height axis unit and orthogonal to $\mathfrak n$, the squared length of
$((dL_x)_e v,s)$ at $(x,t)$ is
\[
 \|e^{-tD}v\|^2+s^2=\|e^{-tD_{\rm r}}v\|^2+s^2.
\]
Thus the two models have identical metrics in these coordinates.
Changing left-invariant metrics is bilipschitz, so the main theorem
applies. For $N=\mathbb R^2$, adding a nonzero infinitesimal rotation
to the identity preserves the geometry. The resulting group cannot
be isomorphic to the original one, since the adjoint action of a
height generator acquires nonreal spectrum and every adjoint
operator in the original Lie algebra has real spectrum.
\end{proof}

For the next two applications we use published reductions.
Two locally compact groups are \emph{commable} if they can be joined
by a finite chain of continuous proper homomorphisms with cocompact
image, with either orientation at each step.

\begin{corollary}[Focal groups]\label{cor:focal}
Two focal hyperbolic locally compact groups are quasi-isometric
if and only if they are commable.
\end{corollary}

\begin{proof}
This is the internal classification in
\cite[Conjecture~19.87]{Cor}. Commability gives quasi-isometry for
compactly generated groups. Conversely the type is invariant by
\cite[Corollary~19.18]{Cor}. In totally disconnected type use
\cite[Proposition~19.74]{Cor}, where the chain need not stay within
focal groups. In connected type the assertion follows from the main
theorem by \cite[Proposition~19.89]{Cor}.

In mixed type, \cite[Corollary~19.71]{Cor} gives representatives
$H[\varpi,q]$, with $H$ purely real Heintze, $\varpi>0$ and $q\ge2$
not a proper power. By \cite[Theorem~19.94]{Cor}, two quasi-isometric
representatives have the same $\varpi$ and $q$ and quasi-isometric
Heintze factors. Indeed, Theorem~8.1 and Remark~8.2 in the author's
text of \cite{Co}
give the factor and parameter reductions, and the common powers
in \cite[Corollary~4]{Dy} force equality of the two bases since
neither is a proper power.
The main theorem identifies these factors. Thus the representatives
are isomorphic, proving also \cite[Conjecture~19.92]{Cor}.
\end{proof}

\begin{corollary}[Nonunimodular horospherical products]\label{cor:sol}
Consider groups
\[
 S=(N_+\times N_-)\rtimes_{\exp(t(D_+\oplus(-D_-)))}\mathbb R,
 \qquad \operatorname{tr}D_+>\operatorname{tr}D_-,
\]
with both factors nontrivial and each pair $(N_\pm,D_\pm)$ as in
the main theorem. Two groups in this class are quasi-isometric if
and only if they are isomorphic.
\end{corollary}

\begin{proof}
Each product consists of pairs $((x,t),(y,-t))$ in the two
Heintze factors, with the larger trace first. To compare their
height parameters we need a negatively curved left-invariant
metric on each factor for which the vertical generator $T$ is
unit and orthogonal to the nilpotent algebra.

Such metrics exist. In a suitable basis of the nilpotent algebra
the off-diagonal Jordan entries are arbitrarily small. Multiplying
all these basis vectors by a common small scalar and declaring the
resulting $X_i$ orthonormal shrinks their bracket constants without
changing the matrix of the derivation. In the limit only
$[T,X_i]=a_i X_i$ remains, with $a_i>0$. The Koszul formula gives
$\nabla_T=0$ on invariant fields, $\nabla_{X_i}T=-a_iX_i$ and
$\nabla_{X_i}X_j=\delta_{ij}a_iT$. Thus the curvature operator is
diagonal with sectional curvatures $-a_i^2$ and $-a_i a_j$ on
the coordinate planes. Strict negativity persists by continuity
and compactness of the space of planes.

The induced path metric on the horospherical product is left invariant.
For a common upper curvature bound of $-1$ we may rescale both
metrics within a product by the same factor. This changes the two
unit height speeds by the same factor. By \cite[\S5.1]{Fer} the
factors are admissible with growth parameters the traces at unit
speed. Thus the strict inequalities required on both sides in
\cite[Theorems~A and~B]{Fer} hold. We obtain quasi-isometries of
corresponding Heintze factors and equality of the two ratios
$\operatorname{tr}D_+/\operatorname{tr}D_-$. The main theorem gives intertwiners $A_\pm$ with factors
$c_\pm=\operatorname{tr}D_\pm/\operatorname{tr}D'_\pm$ by taking
traces. The ratio equality says exactly that $c_+=c_-$. Hence
$A_+\oplus A_-$ integrates with this common change of height to
an isomorphism. The converse follows as before.
\end{proof}

This extends the nonunimodular Carnot case of
\cite[Theorem~C]{Fer}. Dymarz, Fisher and Xie
\cite[Theorem~1.8]{DFX} allow equal traces for factors in their
Carnot and Carnot-by-Carnot families. The strict inequality above
is used in the geometric reduction. For a related realization
theorem for compactly generated locally compact groups in the
unequal-trace case with Carnot or Carnot-by-Carnot factors, see \cite[Theorem~D]{DN}.

\section{A resonant bracket pencil}\label{sec:pencil}

The same linear map must satisfy all three identities in
\eqref{eq:33}. We give a family in which the derivation matrix
is fixed and the bracket determines four points on a projective
line. Three distinct points can always be carried to any other
ordered triple of distinct points. The fourth gives a cross-ratio
which can obstruct quasi-isometry.

Let $U=W=(\mathbb R^2)^4$ and $Z=\mathbb R^3$ with basis
$z_1,z_2,z_3$. Write
\begin{equation}\label{eq:34}
  \begin{gathered}
   B_\lambda(u,w)=\sum_{i=1}^4 u_i^{\mathsf T}w_i\,(z_1+\lambda_i z_2),\\
   (u,w,z)(v,h,k)=(u+v,w+h,z+k+B_\lambda(u,h)).
  \end{gathered}
\end{equation}
Bilinearity of $B_\lambda$ gives associativity. In these ordered coordinates the
exponential of a Lie algebra vector $(u,w,z)$ is $(u,w,z+\tfrac12 B_\lambda(u,w))$. The
mixed bracket $[u,w]$ is $B_\lambda(u,w)$, the brackets within $U$ and within $W$
vanish, and $Z$ is central. Here the $\lambda_i$ are four distinct
real numbers. With $J_0$ given by $J_0 e_2=e_1$, $J_0 e_1=0$,
the derivation is
\[
  \begin{gathered}
   D_U=1+J_0,\qquad D_W=2-J_0^{\mathsf T},\qquad
 D_Z=3+J_Z,\\
   J_Z z_3=z_1,\quad J_Z z_1=J_Z z_2=0,
  \end{gathered}
\]
with scalar terms denoting scalar operators and the first two rules repeated on all
blocks. The two nilpotent contributions to the pairing cancel, since $(J_0u_i)^{\mathsf
T}w_i=u_i^{\mathsf T}J_0^{\mathsf T}w_i$, and $J_Z$ kills its range. Thus $D$ is a
derivation and its flow acts blockwise even in \eqref{eq:34}. The weight-three space
contains both the bracket image and an extra generator whose Jordan chain enters that
image.

The derived plane $Z_0=\langle z_1,z_2\rangle$ is intrinsic. By \eqref{eq:33}, an
isomorphism obtained from any quasi-isometry carries $U,W,Z_0$ to their counterparts,
with
\[
  C B_\lambda(u,w)=B_{\lambda'}(P u,Q_0 w)
\]
for the three invertible restrictions. Write $B_\lambda=B_1z_1+B_2z_2$ as a pair of
matrices in the given bases. Pairing with $(s,t)\in Z_0^*$ gives a block diagonal matrix
with blocks $(s+\lambda_i t)\mathrm{Id}_2$. Hence
\[
  \det(sB_1+tB_2)=\prod_{i=1}^4(s+\lambda_i t)^2.
\]
Changes of $U,W$ bases multiply the determinant by a nonzero constant and $C$ changes
its variables linearly. Thus the unordered projective roots, with multiplicity, are
preserved. Their cross-ratio orbit is the set of
\[
  \frac{(a-c)(b-d)}{(a-d)(b-c)}
\]
over orderings of the four parameters. Permuting the four parameters gives the two orbits
\[
  \begin{aligned}
  (0,1,2,3)&\colon\quad\{-3,-1/3,1/4,3/4,4/3,4\},\\
  (0,1,2,4)&\colon\quad\{-2,-1/2,1/3,2/3,3/2,3\}.
  \end{aligned}
\]
They are disjoint. These groups have identical derivation matrices and cannot be
quasi-isometric. To get a complete invariant we must also mark a
point of the projective line.

\begin{proposition}[Marked pencils]\label{prop:marked}
In \eqref{eq:34} allow any positive number of blocks, replacing
$z_1+\lambda_i z_2$ by any nonzero $v_i\in Z_0=\langle z_1,z_2\rangle$,
with repetitions allowed. Put $J_Z z_3=m\in Z_0$ and $J_Z|_{Z_0}=0$.
Two resulting Heintze groups are quasi-isometric if and only if a
projective isomorphism $\mathbb P(Z_0)\to\mathbb P(Z'_0)$ carries
the multiset of lines $\mathbb R v_i$ onto that of $\mathbb R v'_i$
and respects the marking $\mathbb Rm$ when $m\ne0$. The marking is
absent for $m=0$, and its presence must agree on both sides.
\end{proposition}

\begin{proof}
If $m\ne0$, then $Z_0=\ker J_Z$ and the marking is
$\operatorname{im}J_Z$. If $m=0$, the rank of $J_Z$ forces $m'=0$.
In this case the isomorphism on the derived subspace
$\operatorname{span}\{v_i\}$ extends to an isomorphism of the two
planes even if this span is a line. In either case we obtain
$C:Z_0\to Z'_0$ intertwining the pairings and respecting the marking.
For $\xi\in Z_0^*$ the determinant is $\prod_i\xi(v_i)^2$.
A line occurring $k$ times gives a projective root of multiplicity
$2k$ at its annihilator, so the two multisets match.
Conversely, a linear representative $C$ of the projective
isomorphism satisfies $Cm=\rho m'$ with $\rho\ne0$ (we may take
$\rho=1$ if unmarked), and $Cv_i=d_i v'_{\sigma(i)}$ for a
permutation $\sigma$. We extend $C$ by $z_3\mapsto\rho z'_3$.
On block $i$ the map to block $\sigma(i)$ given by the identity
on the $U$-block and $d_i\mathrm{Id}$ on the $W$-block realizes
the factor $d_i$ in the pairing. Together these maps preserve the
pairing and intertwine all three nilpotent parts. The main theorem
applies.
\end{proof}

\section{Boundary examples and optimal distortion}\label{sec:limits}

The first four examples show how a quotient can conceal a Jordan
chain, how a change of basis can move its endpoint in a bracket
pencil, and why the base point and the adjoint action matter
when comparing displacements. The shear that survives rescaling
suggests a quantitative question. Can a shear have smaller
distortion than every dilation-equivariant isomorphism?
We answer this for two weights in Sections~\ref{sec:loss}
and~\ref{sec:metric}, then compare the two optima as the dimension
and the gauges vary.

\subsection{Jordan chains across a quotient}

The plane already shows why the induction keeps track of lifts.
In the example from the Introduction the two derivations and
their common invariant line are
\[
  D= \begin{pmatrix}1&1\\0&1\end{pmatrix},
 \qquad D'=I,\qquad I_0=\mathbb R e_1.
\]
Both the restrictions to $I_0$ and the induced derivations on the quotient are
identical. Yet the off-diagonal entry of $e^{tD}$ is $te^t$, and the two derivations
have different kernel dimensions after subtracting the identity. No choice of time scale
equates them. Thus separate isomorphisms on the ideal and quotient can give a false
positive even in dimension two.

A single logarithmic exponent also loses information. The partitions $(3,2,2)$ and
$(3,3,1)$ have dimension seven, three blocks and maximal block size three. The nullities
of the successive powers of their nilpotent parts are $(3,6,7)$ and $(3,5,7)$. In the
proof, the full maps lifting the quotient blow-ups retain the ideal identification
exactly. Boundedness in \eqref{eq:25} then forces the intertwiner to match the whole
Jordan chain, including its passage across a quotient. In original time coordinates the
comparison uses target time $(m_1/m_2)t$ for source time $t$.

\subsection{A shear that survives every dilation}

On the nonabelian groups of Section~\ref{sec:pencil}, the shear
from the Introduction contributes an additional bracket term to a
displacement. A primitive of the shear cancels its first-order part.
In \eqref{eq:34} let $\lambda_1=0$, let $u_*$ be the first vector
in the first $U$ block and $x$ the first coordinate of the first
$W$ block. The two functions are
\[
  a(x)=\sqrt{|x|},\qquad H(x)=\tfrac23 x\sqrt{|x|}.
\]
Consider the map
\[
  S(u,w,z)=(u+a(x)u_*,\,w,\,z+H(x)z_1).
\]
We check that $S$ is bilipschitz. In the ordered coordinates of \eqref{eq:34} the left
displacement has components
\[
  (\Delta u,\ \Delta w,\ \Delta z-B_\lambda(u,\Delta w)).
\]
If its gauge is $r$, then $|\Delta x|\le C r^2$ because the first $W$ coordinate kills
the nilpotent part. The polynomial change between ordered and exponential coordinates
described in Section~\ref{sec:pencil} intertwines the dilations. Thus the normalized
ordered displacement is in a fixed compact set. Under $S$ the added $U$ displacement is
along a weight-one eigenvector and has size at most $|\Delta x|^{1/2}$. The added
central displacement is along the weight-three eigenvector $z_1$, with coefficient
\[
  H(x+\Delta x)-H(x)-a(x)\Delta x
 =\int_0^{\Delta x}(a(x+t)-a(x))\,dt.
\]
Its absolute value is bounded by $\tfrac23|\Delta x|^{3/2}$. Both errors therefore stay
bounded under normalization by $\delta_{1/r}$. The inverse uses the negatives of the
same two functions and satisfies the same estimate.

At $x=0$ the transverse shift has no finite ordinary derivative. Since $a(r^2x)=ra(x)$
and $H(r^2x)=r^3H(x)$, we have $\mathcal D_r S=S$ at the identity for every $r>0$. A
sequence of dilations alone need not converge to a homomorphism.

The bracket itself can still be read from two edges. With
$b=B_\lambda(u,h)$, these are
\[
  \begin{gathered}
   (u,w,z)\ \longrightarrow\ (u,w+h,z+b),\\
   (0,w,z+b)\ \longrightarrow\ (0,w+h,z+b).
  \end{gathered}
\]
The ordered central coordinate differences after $S$ are $b+\Delta H\,z_1$ and $\Delta
H\,z_1$. Their difference is exactly $b$. For $\lambda=(0,1,2,3)$, composing
with the linear change of basis $(P,Q_0,T)$ below changes the answer to $Tb=B_{\lambda'}(Pu,Q_0h)$. The general argument
uses central differences of translates in Lemma~\ref{lem:left} and transported shifts in
\eqref{eq:29}, so it does not require this special coordinate decomposition.

\subsection{The pencil and the position of the Jordan chain}

The unmarked pencil can distinguish groups with identical Jordan
forms. Conversely, a change of basis identifying two pencils need
not respect the end of a Jordan chain. For the first phenomenon
consider the parameters $(0,1,2,3)$ and $(0,1,2,4)$ in
\eqref{eq:34}. Each nilpotent algebra has dimension 19.
The weight-one and weight-two layers each have four size-two blocks.
The weight-three layer has one size-two and one size-one block. In both examples $J_Z
z_3=z_1$ is in the derived plane. The common weights make the mixed bracket resonant
since $1+2=3$. The disjoint projective cross-ratio orbits in Section~\ref{sec:pencil}
preclude any simultaneous bracket and derivation isomorphism. This obstruction uses a
full two-dimensional pencil, even though the roots occur with multiplicity two.

For comparison, start with $\lambda=(0,1,2,3)$ and change coordinates by
\[
  T=\begin{pmatrix}2&1&3\\1&2&-2\\0&0&1\end{pmatrix},
 \qquad \lambda'_{\sigma(i)}=\frac{1+2\lambda_i}{2+\lambda_i},
 \qquad \sigma=(3,1,4,2)
\]
where the tuple lists the images of $1,2,3,4$. Send block $i$ to block $\sigma(i)$ by
\[
  P_i=1+iJ_0,\qquad Q_i=(2+\lambda_i)(P_i^{-1})^{\mathsf T}.
\]
Since $P_i^{\mathsf T}Q_i=(2+\lambda_i)\mathrm{Id}_2$ and $T(z_1+\lambda_i
z_2)=(2+\lambda_i)(z_1+\lambda'_{\sigma(i)}z_2)$, we have $T
B_\lambda(u,w)=B_{\lambda'}(Pu,Q_0 w)$, with $Q_0$ assembled from the $Q_i$. The maps
$P_i$ and $Q_i$ commute with their respective nilpotent parts. The transported central
nilpotent part kills $z_1,z_2$ and maps $z_3$ to $2z_1+z_2$. Keeping the original $J_Z$ in the new coordinates would
rule out \emph{every} witness. Indeed, the original marked point
belongs to the four-point set, whereas none of the transformed
parameters is zero. Proposition~\ref{prop:marked} then separates the
two groups even though the unmarked pencils are equivalent.

\subsection{A noncentral fiber correction in step six}

The adjoint term in \eqref{eq:29} can affect several weights
even when the shift takes values in the center of the fiber.
Here one nilpotent operator accounts for all these terms. Let $E$
have basis $E_0,\ldots,E_5$, let $M E_j=E_{j+1}$ with $M E_5=0$,
and write $R(t)=e^{tM}$. The group law is
\[
  (x,a,b,v)(y,c,d,w)
  =(x+y,a+c,b+d,v+R(x)w+ad E_5).
\]
Associativity follows from $R(x+y)=R(x)R(y)$ and $R(x)E_5=E_5$. The brackets are
$[X,E_j]=E_{j+1}$ for $j<5$ and $[A,B]=E_5$. The weights $2,5,6$ on $X,A,B$ and $1+2j$
on $E_j$ make a positive derivation. The ideal $I=\{x=0\}$ is nonabelian with center
$E$, and conjugation by $X$ acts nontrivially on $E$.

A period along $X$ must account for the entire chain of brackets, here of length six.
Conjugating $\exp(t^{-5}E_0)$ by $\exp(tX)$ gives log coordinates
\[
  \sum_{j=0}^5 t^{j-5}E_j/j!\ \longrightarrow\ E_5/120.
\]
A vanishing input edge produces a nonzero limiting direction. In Lemma~\ref{lem:period} one passes to a central
quotient as soon as such a line of periods is central. In this example
the same argument then recovers $E_4$ modulo $E_5$ and continues
down to $E_1$. The ideal generated by $X$ is exactly
$\langle X,E_1,\ldots,E_5\rangle$. The projection onto the
$E_0$-coordinate is a uniformly continuous homomorphism with
periods along $X$ but none along $E_0$ except the identity.

To see the transport in \eqref{eq:29}, define $\alpha(x)=\max(0,\min(x,1))$ and
\[
  p(x)=\int_0^x R(t)E_0\,d\alpha(t),\qquad
 p_j(x)=\alpha(x)^{j+1}/(j+1)! .
\]
The map $F(x,a,b,v)=(x,a,b,v+p(x))$ has right shift $s(g)=R(-x)p(x)$, so $F(g)=g\exp
s(g)$. For $h$ of first coordinate $y$, the correction \emph{on the right of} $g^{-1}h$
in $F(g)^{-1}F(h)$ is
\[
  s(h)-R(x-y)s(g)=R(-y)(p(y)-p(x)).
\]
The $j$th component is $\int_x^y(t-y)^j\,d\alpha(t)/j!$, so its absolute value is at
most $\min(|y-x|,1)|y-x|^j/j!$ by integration. This is at most $|y-x|^{j+1/2}/j!$, the
required power for weight $1+2j$ against weight two. Indeed, if $r$ is the input
distance, then $|y-x|\le C r^2$. The correction is therefore bounded after dilation by
$1/r$ in every component. Replacing $p$ by $-p$ gives the inverse estimate, so the map
is bilipschitz. A normalized translate by first coordinate $k$ uses $R(-k)(p(k+x)-p(k))$
in place of $p(x)$ and satisfies the same estimate.

The ordinary difference $s(h)-s(g)$ omits $(\mathrm{Id}-R(x-y))s(g)$. For example, at
$x=1$ and $y=0$ we have $s(g)=\int_{-1}^0 R(t)E_0\,dt$. The omitted term then has
component $((-1)^j-1)/(j+1)!$ on $E_j$, nonzero for $j=1,3,5$. Equation \eqref{eq:29}
retains the entire adjoint action. Averaging only the right shifts is legitimate because
all participating maps agree on the quotient and implement the same conjugation on the
fiber.

\subsection{The exact threshold for two weights}\label{sec:loss}

Convexity entered the proof when we averaged displacements in a
section of a logarithmic ball. If the average leaves the ball, a
different choice of isomorphism might still preserve both bounds.
For a pair of homogeneous gauges we measure the loss by the ratio
\[
  \mathcal R=
   \frac{\inf_{\Phi}\operatorname{dist}(\Phi)}
        {\inf_F\operatorname{dist}(F)},\qquad
  \operatorname{dist}(F)=\operatorname{Lip}(F)\operatorname{Lip}(F^{-1}).
\]
The infima are over dilation-equivariant Lie group isomorphisms and
over bilipschitz equivalences, respectively. We denote these two
infima by $L$ and $M$, so that $\mathcal R=L/M$. Here we vary the
gauges on a fixed group. By composing with an equivariant isomorphism,
the same comparison applies to two equivalent groups.

Suppose $D$ is diagonalizable with weights $1,b$, where $b>1$. Write
\[
 \mathfrak n=V\oplus W,\quad V=V_1,\quad W=V_b,\quad
 U=[V,V],\quad Z=V\cap Z(\mathfrak n),\quad d_0=\dim Z .
\]
The space $W$ is central, and $U\subset W$ vanishes unless $b=2$.
A shear from $W/U$ to $Z$ can move a vertical edge off the vertical
axis. To do so by a definite fraction of its length at every scale
on a line, the shear must embed a snowflake of that line into $Z$.

\begin{proposition}[Two weights]\label{prop:loss}
Every bilipschitz equivalence between any two homogeneous
quasidistances on this group can be replaced, with both bounds
unchanged, by an equivariant isomorphism precisely in the following cases.
\[
                    W=U \quad\text{or}\quad d_0\le b .
\]
In all other cases, for every $M>1$ there are two such quasidistances
for which the optimal distortions are $M^2$ for equivariant
isomorphisms and $M$ for bilipschitz equivalences.
\end{proposition}

\begin{proof}
The subgroup generated by $\exp V$ has Lie algebra $V\oplus U$
and is normal. The first limit $P$ in the proof of
Corollary~\ref{cor:first} already acts on this subgroup by an
equivariant isomorphism onto itself. Indeed, by \eqref{eq:26} the
restriction is an injective homomorphism preserving weights. Its
linear map on $V$ is onto, and brackets then give surjectivity
on $U$. Denote the two restrictions by $A$ and $C$.

At this stage $P$ retains both original bounds, since only
translations, dilations and a limit have been used. The fiber
identities now determine $P$ everywhere from its values on
representatives of $W/U$. We use a complement $T$ of $U$ in $W$
for these representatives.

For $t\in T$, $P(\exp t)$ centralizes $\exp V$ by \eqref{eq:26}, hence
is central. In exponential coordinates we therefore have
\[
    P(x,u+t)=(Ax+h(t),Cu+k(t)),\qquad h(t)\in Z,\quad k(t)\in W .
\]
With $p=1/b$, comparison with the gauge
$B(x,w)=\max(\|x\|,\|w\|^p)$ shows that $h$ is $p$-H\"older and
$k$ is Euclidean Lipschitz. Thus we can linearize the vertical
component without any differentiability assumption on $h$.
By Rademacher's theorem $k$ has a differentiability point $t_0$.
In a further limit of $\mathcal D_r T_{\exp t_0}P$ as $r\downarrow0$,
the vertical term becomes $Lt$, where $L=dk_{t_0}$, since it is
the limit of $r^{-b}(k(t_0+r^bt)-k(t_0))$. The new $h$ is still
$p$-H\"older and vanishes at zero. The induced linear map
$T\to W/U$ is bijective by the quotient bounds. Thus with
$B_0(u+t)=Cu+Lt$ for $u\in U$, the map with both original bounds
now has the form
\begin{equation}\label{eq:normal}
 (x,w)\longmapsto(Ax+h(t),B_0w),\qquad w=u+t.
\end{equation}
Deleting $h$ gives an equivariant isomorphism $\Phi$, since
$B_0$ is invertible and the bracket is already preserved on $V$.

If $T=0$ this proves the first assertion. When $d_0\le b$ we
can test the bounds for $\Phi$ separately on each line in $T$.
Fix $0\ne t\in T$. The map $s\mapsto h(st)$ cannot embed the
snowflaked interval $([0,1],|s-s'|^p)$ bilipschitzly in $Z$.
Indeed the source line with weight $b$ has trace $b\ge d_0$.
Corollary~\ref{cor:positive} would give an equivariant isomorphism
to a space of weight one. This also handles the equality case.
Thus there are $s_j$ and $\ell_j>0$
with $s_j,s_j+\ell_j\in[0,1]$ such that
\[
  \ell_j^{-p}\big(h((s_j+\ell_j)t)-h(s_jt)\big)\longrightarrow0 .
\]
For any $v=(x,u+t)$ apply the two bounds to the edge starting at
$\exp(s_jt)$ with right increment $\delta_{\ell_j^p}\exp v$.
After applying $\delta_{\ell_j^{-p}}$ the image displacement differs
from $\Phi(\exp v)$ just by the displayed central vector. Passing
to the limit proves both bounds for $\Phi$ at $\exp v$. They already
hold for $t=0$. Only the testing edges depend on $t$.

\smallskip\noindent\emph{A shear and two test points.}
Now $T\ne0$ and $d_0>b$. By \cite[Proposition~4.12]{Ass}, the least
Euclidean embedding dimension of the snowflaked interval is the
least integer strictly greater than $1/p=b$. Thus there is a map
$h:\mathbb R\to Z$ and $0<c\le1$ with
\[
         c|s-t|^p\le\|h(s)-h(t)\|\le |s-t|^p .
\]
Indeed, equivalence of norms allows us to normalize the upper
bound to one. Rescaling the embedding to $[-j,j]$ preserves
the bounds, and after translation to fix zero we obtain the map
on the line by taking a locally uniform limit.
Choose a norm-one functional $\lambda$ on $W$ annihilating $U$.
For $\eta>0$ consider the shear
\[
                  F_\eta(x,w)=(x+\eta h(\lambda w),w).
\]
If an input displacement is $(x,w)$, its image displacement is
$(y,w)$ with
\[
          \eta c|\lambda w|^p\le\|y-x\|\le\eta\|w\|^p .
\]
Indeed the corrections are central and $\lambda$ kills the bracket
term in the group law. For $w\ne0$ set
\[
 R=\|w\|^p,\quad s=\frac{\|x\|}{\eta R},\quad
 s'=\frac{\|y\|}{\eta R},\quad q=\frac{|\lambda w|}{\|w\|},
 \qquad \gamma=2^{-p}c .
\]
Thus $|s'-s|\le1$, and $s+s'\ge\gamma$ when $q\ge1/2$.

We use gauges of the form
\[
       \rho_f(x,w)=\max\{\|x\|,R f(s,q)\},\qquad
       \rho_f(x,0)=\|x\|.
\]
The profiles used below are continuous, bounded and bounded away
from zero, so these are continuous symmetric homogeneous
quasidistances comparable to $B$. The source profile will always
satisfy $f\ge1$ and $f(0,q)=1$. For a target profile $g$, every
equivariant isomorphism $\Phi$ then satisfies
\begin{equation}\label{eq:vertical}
 \operatorname{dist}(\Phi)\ge
 \frac{g(0,1)}{\max\{12\eta,g(12,1)\}} .
\end{equation}
Indeed, take $\lambda w_0=\|w_0\|=1$ and compare the preimages of
$(0,w_0)$ and $(z,w_0)$ with $\|z\|=12\eta$. Since $\Phi$ is block
diagonal, the preimages have the same vertical coordinate and the
first has zero horizontal coordinate. The second source gauge is
therefore at least the first.

The target profile will have a peak at $(0,1)$. The shear moves
the preimages of this peak into a small annulus, where we raise the
source profile. With $u_+=\max(u,0)$ put
\[
 \begin{aligned}
 P(s)&=\min\{1,2s/\gamma,(3-s)_+\},\\
 Q(s)&=\min\{1,(12-s)_+/8\},\\
 H(s,q)&=(1-2s/\gamma)_+(2q-1)_+ .
 \end{aligned}
\]
Two implications govern the change of profiles.
\begin{equation}\label{eq:plateau}
 P(s)>0\ \Longrightarrow\ Q(s')=1,\qquad
 H(s',q)>0\ \Longrightarrow\ P(s)=1 .
\end{equation}
The first follows from $s'<4$. For the second we have $s'<\gamma/2$
and $q>1/2$, so $\gamma/2<s<2$.

For $M>1$ and $0<\eta\le\min\{1/13,(M-1)/2\}$ the required
profiles are
\[
 f=1+(M-1)P,\qquad g=1+(M-1)Q+(M^2-M)H .
\]
The source gauge is $\rho_f$. Since the shear changes the horizontal
norm by at most $\eta R$, adding this amount to the horizontal term
in the target prevents a decrease in that term. We thus take
\[
 \widetilde\rho_g(y,w)=\max\{\|y\|+\eta R,R g(s',q)\}
\]
with the usual horizontal value at $w=0$. Since $13\eta\le1$,
the two target test values are still $M^2$ and $1$. The identity
attains the lower bound $M^2$ in \eqref{eq:vertical}, since
$f(s,q)\le g(s,q)\le M^2 f(s,q)$ and $1+\eta\le M$.
For $F_\eta$, \eqref{eq:plateau} gives
$f(s,q)\le g(s',q)\le M f(s,q)$. Also
$\|x\|\le\|y\|+\eta R\le\|x\|+2\eta R\le M\rho_f(x,w)$.
Thus $F_\eta$ has bounds $1,M$.

For the reverse inequality take any equivalence with bounds
$\alpha,\beta$ and reduce it to \eqref{eq:normal}, writing $h$ now
for its own shear. Write
$K=\beta/\alpha$, $w=B_0^{-1}w_0=u+t$ and $R=\|w\|^p$.
The preimage of $(z,w_0)$ has source gauge at least $R$, so
$\alpha R\le1$. Applying the upper bound to $(0,w)$ gives
$\|h(t)\|\le\beta R$, while the horizontal lower bound gives
$\|A^{-1}h(t)\|\le KR$. The preimage of $(0,w_0)$ is
$(-A^{-1}h(t),w)$ and has gauge at most $R\max(K,M)$. Therefore
\[
             M^2\le\beta R\max(K,M)\le K\max(K,M).
\]
This forces $K\ge M$. The target quasi-triangle constants diverge
as $M\to\infty$, as seen by multiplying $(z,w_0)$ and $(-z,w_0)$.
\end{proof}

For example, with weights $1,2$ on $\mathbb R^d\times\mathbb R$,
the first dimension $d$ allowing unbounded loss is three.

\subsection{The same threshold for distances}\label{sec:metric}

In the preceding examples the quasi-triangle constants become
unbounded. For distances it suffices to make the ratio of the two
test values slightly larger than the distortion of the shear.
This leaves room to enforce the triangle inequality by a small
perturbation.

\begin{proposition}\label{prop:metric}
With the same two weights $1,b$, preservation of both bounds for
every pair of homogeneous distances has the same criterion
$W=U$ or $d_0\le b$. If it fails, there exist pairs with
$\mathcal R>1$ for which the bilipschitz constant of the identity
is arbitrarily close to one.
\end{proposition}

\begin{proof}
Proposition~\ref{prop:loss} leaves only the case $W\ne U$ and
$d_0>b$. We keep the horizontal norm fixed and perturb the vertical
term. In the notation of Section~\ref{sec:loss}, let
$\eta=\varepsilon$ with $0<\varepsilon<1/20$, and put
\[
 a=\gamma/16,\qquad f=1+\varepsilon aP,\qquad
 g=1+\varepsilon(2Q-1+aH).
\]
The profiles lie between $1-\varepsilon$ and $1+2\varepsilon$.
By \eqref{eq:plateau},
\[
 (1-\varepsilon) f(s,q)\le g(s',q)\le (1+\varepsilon)f(s,q).
\]
Indeed, if $f(s,q)>1$ then $g(s',q)\ge1+\varepsilon$, and if
$g(s',q)>1+\varepsilon$ then $f(s,q)=1+\varepsilon a$.
The horizontal norm changes by at most $\varepsilon R$.
Thus $\|y\|\le(1+\varepsilon)\rho_f(x,w)$. If $\rho_f(x,w)=\|x\|$,
then $\|y\|\ge\|x\|-\varepsilon R\ge(1-\varepsilon)\rho_f(x,w)$.
Otherwise the vertical estimate gives the lower bound. Horizontal
displacements with $w=0$ are unchanged. Hence \eqref{eq:vertical} gives
\[
 \operatorname{dist}(F_\varepsilon)\le
 \frac{1+\varepsilon}{1-\varepsilon}
 <\frac{1+(1+a)\varepsilon}{1-\varepsilon}
 \le\operatorname{dist}(\Phi)
\]
for every equivariant isomorphism, since $12\varepsilon<1-\varepsilon$.

\smallskip\noindent\emph{The triangle inequality.}
The only contribution from the group law that requires an estimate
is the bracket. Multiplying the norm on $W$ by a scalar gives
$\|[x,y]/2\|\le\kappa\|x\|\|y\|$, with $\kappa$ as small as needed
and zero if $b\ne2$. We choose $\lambda$ with respect to this norm.
The estimates below are uniform in the choice of norm and functional.

Write $\rho=\max(\|x\|,J(x,w))$ for either gauge, where
$J(x,w)=R(1+\varepsilon\psi(s,q))$ and $J(x,0)=0$. As a function of
$s$, $\psi$ is $1/2$-Lipschitz and constant beyond $12$. Its
Lipschitz constant in $q$ is at most one. Thus $J$ is
$1/2$-Lipschitz in $x$. For fixed $x,q$, its derivative in $R$
on each smooth piece is $1+\varepsilon(\psi-s\partial_s\psi)$,
of absolute value at most two. In particular, for
$\|w\|^p>A/2$ and $\|z\|\le\|w\|/2$,
\begin{equation}\label{eq:verticalchange}
 |J(x,w+z)-J(x,w)|\le C_b A^{1-b}\|z\|.
\end{equation}
Indeed the change in $R$ is at most $C_b\|w\|^{p-1}\|z\|$ and
the change in $q$ is at most $4\|z\|/\|w\|$.

For elements $(x,w),(y,v)$ of gauges $A\ge B>0$, the product
is $(x+y,w+z)$ with $z=v+[x,y]/2$. The horizontal term is already
bounded by $A+B$. For the vertical term we have
\[
 \|w\|\le (A/(1-\varepsilon))^b,\qquad
 \|z\|\le (B/(1-\varepsilon))^b+\kappa AB ,
\]
where the last term occurs only for $b=2$. If $B\le\tau A$, then
$\|z\|\le(2^b\tau^{b-1}+\kappa)A^{b-1}B$. Choose $\tau>0$ and
then $\kappa$ small enough, depending only on $b$, that for
$\|w\|^p>A/2$ we have $\|z\|\le\|w\|/2$ and the right side of
\eqref{eq:verticalchange} is at most $B/2$. The horizontal change
in $J$ costs at most another $B/2$. For $\|w\|^p\le A/2$ the same
smallness choices give $\|w+z\|^p\le3A/4$, so $J(x+y,w+z)\le A$.
Indeed, writing $\Delta=2^b\tau^{b-1}+\kappa$, it suffices to take
$C_b\Delta\le1/2$ and
$\tau\Delta\le\min\{2^{-b-1},(3/4)^b-2^{-b}\}$.

Finally, for $\tau\le B/A\le1$ we have
\[
 J(x+y,w+z)\le
 (1+2\varepsilon)\left(\frac{A^b+B^b}{(1-\varepsilon)^b}
                                  +\kappa AB\right)^{1/b}.
\]
At $\kappa=\varepsilon=0$ the ratio of this expression to $A+B$
has maximum strictly below one on that compact range. Decreasing
$\kappa$ if necessary and then taking $\varepsilon$ sufficiently
small proves subadditivity. The order $A\ge B$ entails no restriction,
by inversion and symmetry. Both gauges lie between
$1-\varepsilon$ and $1+2\varepsilon$ times $B(x,w)$, so the
bilipschitz constant of the identity tends to one.
\end{proof}

For arbitrary weights $a_1<a_2$ the quasidistance criterion uses
$b=a_2/a_1$, by taking the $a_1$th power of the gauges. The optimal
pair $M^2,M$ is recovered by starting with parameter $M^{a_1}$ in
the normalized construction. For distances
the positive conclusion follows in the same way. The examples for
weights $1,b$ give distances for weights $a_1,a_2$ by taking the
$1/a_1$ power when $a_1\ge1$. If $a_1<1$, subdivision on an eigenline
of weight $a_1$ rules out homogeneous distances.

\subsection{The range of the two optimal distortions}\label{sec:range}

For homogeneous quasidistances we now ask which pairs of optimal
distortions can occur at a fixed weight $b>1$ when the dimension
may vary. Write $p=1/b$. The increments of a shear at different
scales cannot be prescribed independently. For example, if $3^p=2$,
the sum of the three normalized increments over consecutive unit
intervals is twice the normalized increment over their union.
In a comparison using three forward and two reverse steps the
shear therefore cancels.

Write $[t]$ for unit mass at $t$. Let $\ell_b$ be the least number
of intervals $s_i<t_i$, allowing repetitions, for which
\begin{equation}\label{eq:relation}
 \sum_i \epsilon_i (t_i-s_i)^{-p}([t_i]-[s_i])=0,\qquad
 \epsilon_i\in\{1,-1\},\qquad \sum_i\epsilon_i=1 .
\end{equation}
Set $\ell_b=\infty$ if there is no such family. The last condition
means that after alternating forward and reverse steps we end on
the target side.

\begin{proposition}[Optimal distortions at a fixed weight]\label{prop:range}
As the abelian group with diagonalizable dilations of weights
$1,b$ and its two homogeneous quasidistances vary,
the possible pairs of optimal distortions for bilipschitz equivalences
and dilation-equivariant isomorphisms, respectively, are
\[
                  (1,1)\quad\text{and}\quad (M,L),\qquad
                  1<M\le L\le M^{\ell_b},
\]
where $(M,L)$ is finite and the upper bound is omitted for
$\ell_b=\infty$. For each odd integer $m\ge3$ with $m\le\ell_b$,
a single finite-dimensional group realizes all pairs with
$1<M\le L\le M^m$ as the gauges vary.
\end{proposition}

\begin{proof}[Proof of the upper bound]
Both optima are attained. Indeed, after translation to fix zero
and dilation of the target to make the lower bound one, a minimizing
sequence has a convergent subsequence by \eqref{eq:18}. The
homomorphism and dilation identities are closed under this convergence.
By \eqref{eq:normal} an optimal equivalence can thus be taken in
the form $(x,t)\mapsto(Ax+h(t),B_0t)$ with bounds $1,M$.
If $M=1$, the increment $h(t+w)-h(t)$ is independent of $t$ for
every $w$. Indeed, two distinct values would give a nonzero
horizontal period of the target gauge on the slice over $B_0w$,
by varying the horizontal increment over all of $V$. This contradicts
properness. Thus $h$ is additive, and its global $p$-H\"older bound
forces $h=0$. Equal gauges realize $(1,1)$.

Suppose $\ell_b=2n-1<\infty$ and choose a minimizing family.
For fixed $w$ let
\[
 v_i=(t_i-s_i)^{-p}\big(h(t_iw)-h(s_iw)\big).
\]
Testing the increment $((t_i-s_i)^p x,(t_i-s_i)w)$ at $(0,s_iw)$
and rescaling gives, for every $x$,
\[
 \rho(x,w)\le \rho'(Ax+v_i,B_0w)\le M\rho(x,w).
\]
Of the $2n-1$ signs, $n$ are positive. Pairing each negative
sign with a positive one allows us to alternate the two comparisons.
A forward step $i$ followed by a reverse step $j$ changes $x$ by
$A^{-1}(v_i-v_j)$ and the gauge by a factor in $[1/M,M]$. After
these $n-1$ pairs and the remaining positive step we reach
$(Ax,B_0w)$, since $\sum_i\epsilon_i v_i=0$ by \eqref{eq:relation}.
This gives bounds $M^{1-n},M^n$ for the equivariant map and proves
$L\le M^{2n-1}$.
\end{proof}

For the converse we need a curve whose increments admit no shorter
cancellation, even in the limit, with one more plus than minus sign.
We can exclude all such cancellations up to any finite cutoff below
$\ell_b$, allowing the dimension to depend on the cutoff.

\begin{lemma}[Separated increments]\label{lem:increments}
For each integer $1\le k<\ell_b$ there is a map $h:\mathbb R\to\mathbb R^d$
whose compact set of normalized increments
\[
 S=\overline{\{l^{-p}(h(t+l)-h(t)):t\in\mathbb R,\ l>0\}}
\]
lies in the Euclidean unit ball. No signed sum of at most $k$
members of $S$ with sign sum one vanishes.
\end{lemma}

\begin{proof}
A signed sum of increments over at most $k$ intervals involves at
most $2k$ endpoints. For a real signed measure of mass zero on
so few points of the circle, the first $k$ Fourier moments and
their conjugates give enough consecutive moments to test vanishing
by a Vandermonde determinant.
To read these moments for intervals of comparable lengths we need
a frequency adapted to their common scale. Grouping dyadic exponents
by residue modulo a large integer $a$ puts successive frequencies
in each coordinate a factor $2^a$ apart, so that we can isolate
one scale by estimating the two tails.

In complex coordinates the curve is given by
\[
 h_{j,r}(t)=\sum_{v\equiv j\bmod a}2^{-vp}(e^{ir2^v t}-1),
 \qquad j\in\mathbb Z/a\mathbb Z,\quad 1\le r\le k .
\]
With $u=2^v l$ each normalized summand has size at most
$\min(ku^{1-p},2u^{-p})$. The two geometric tails give convergence
and bounded normalized increments. We rescale to the stated bound
only after choosing $a$.

If separation fails for arbitrarily large $a$, there is a sequence
along which the number of terms and the signs $\epsilon_i$ of sum
one are fixed. By the definition of the closure we can find actual
increments $(t_i,l_i)$ whose signed sum after normalization has
norm at most $1/a$. Multiplying both parameters by $2^a$ does not
change the normalized increment. On the circle of $\log_2 l_i$
modulo $a$ the largest gap has length at least $a/k$. Cutting there
gives representatives with $\max l_i/\min l_i\le 2^{a(1-1/k)}$.
After passage to a subsequence all ratios converge in $[0,\infty]$.
Two lengths belong to the same class if their ratio has a finite
positive limit.

For each class choose $v$ so the largest $2^v l_i$ in the class
lies in $[1/(2k),1/k]$. In the coordinates $j=v\bmod a$ the terms
at all other indices $v+sa$, $s\ne0$, contribute
$O_{k,p}(2^{-ap/k}+2^{-a(1-p)/k})$ by the span bound.
At index $v$ terms outside the class tend to zero. Within the
class we may pass to limits $2^v l_i\to u_i\in(0,1/k]$ and
$e^{i2^v t_i}\to z_i$. Thus the real signed measure on the circle
\[
       \sum_{i\text{ in the class}}\epsilon_i u_i^{-p}
                 ([z_i e^{iu_i}]-[z_i])
\]
has vanishing moments of orders $1,\ldots,k$, hence also of orders
$-k,\ldots,0$. It is zero by the Vandermonde determinant, since
there are at most $2k$ atoms. The positively oriented arcs just
used have total length at most one. Cutting the circle outside
these arcs gives a zero measure on the line with interval lengths $u_i$.
Combining these interval families over all classes gives
\eqref{eq:relation} with at most $k$ terms, a contradiction.
\end{proof}

\begin{proof}[Realization in Proposition~\ref{prop:range}]
Two independent constraints determine the geometry of the example.
On an extra horizontal plane we force distortion at least $M$ for
every bilipschitz equivalence. A shear will attain this bound.
For equivariant isomorphisms we force the lower bound $L$ using
two widely separated points on a common ray in the horizontal
profile coordinates. Linearity ties the positions of their preimages
to one another.

Suppose $2n-1\le\ell_b$ with $n\ge2$. For $k=2n-3$ let $h,S$ be
as in Lemma~\ref{lem:increments}, with $S$ in the first summand of
$V=\mathbb R^d\oplus\mathbb R^2$. Given $1<M\le L\le M^{2n-1}$,
write $H=\sqrt{L/M}$, so $1\le H\le M^{n-1}$. Since $L=MH^2$,
a ratio of gauges $MH$ on the vertical axis and a ratio at most
$1/H$ at one of the two test points will suffice after normalization.

\smallskip\noindent\emph{Propagation of the bounds.}
Wherever one profile takes the value one, the shear bounds the
other profile on a whole set of translates.
A forward step adds an element of $S$, and a reverse step subtracts
one. Thus after $j$ pairs the possible shifts form the Minkowski
sum $C_j=j(S-S)$ of $j$ copies of $S-S$, with $C_0=\{0\}$.
For the two distant points $Y=\{y_1,y_2\}$ to be chosen, let
\[
 \begin{aligned}
 U_j&=C_j\cup(Y-S+C_j) &&(0\le j\le n-2),\\
 E_0&=Y,\qquad E_{j+1}=U_j+S &&(0\le j\le n-2).
 \end{aligned}
\]
Here $Y-S=Y+(-S)$. We prescribe the value one on $U_0$ in the
source and $E_0$ in the target. A forward step allows an increase
by a factor $M$, and a reverse step allows no increase.
For $D>0$ this leads to the continuous profiles
\[
 \begin{aligned}
 f(u)&=\min\{H,\ \min_{0\le j\le n-2}(M^j+D\operatorname{dist}(u,U_j))\},\\
 g(u)&=\min\{MH,\ \min_{0\le j\le n-1}(M^j+D\operatorname{dist}(u,E_j))\}.
 \end{aligned}
\]
The inclusions give
\begin{equation}\label{eq:propagate}
           f(u)\le g(u+v)\le M f(u)\qquad(v\in S).
\end{equation}
Indeed, $U_j+S=E_{j+1}$ and $E_j-S\subset U_j$ for $j\le n-2$,
so the respective distances to these sets can only decrease
under the corresponding translations by $v$ and $-v$.
At the last target level $M^{n-1}\ge H$ suffices.

By separation, $C_{n-2}-S$ misses zero. Let its distance from zero
be $d_*>0$. Choose $y_1,y_2$ on the same ray with lengths $R_1,R_2$
such that
\[
 R_1>L(k+2),\qquad R_2/R_1>\max\{2L,2(k+2)/d_*\}.
\]
For $1\le j\le n-1$, $E_j=(C_{j-1}+S)\cup(Y+C_j)$ misses
zero, by separation and the choice of $R_1$. Thus for sufficiently
large $D$ we have
\[
 f(0)=1,\qquad g(0)=MH,\qquad g(y_1)=g(y_2)=1 .
\]
Also, if $f(u)<H$, then either $\|u\|\le k+2$ or
\begin{equation}\label{eq:annulus}
              d_*/2\le\|u-y_i\|\le k+2\quad\text{for some }i.
\end{equation}
Indeed the $C_j$ increase with $j$, and we may take
$H/D<\min(1,d_*/2)$.

\smallskip\noindent\emph{The gauges.}
On the extra plane the ratio between the lengths of a diagonal
and a side of the unit square will give the obstruction to small
distortion. For $0<q<2$ determined by $2^{1/q-1/2}=M$ we use
$\|z\|_q=(|z_1|^q+|z_2|^q)^{1/q}$ even when $q<1$.
Write $X=(x,z)\in V$ and let $t\in\mathbb R$ have weight $b$.
For $t\ne0$ put $R=|t|^p$, $u=\operatorname{sgn}(t)X/(\eta R)$.
Our gauges are
\[
 \begin{aligned}
 \rho(X,t)&=\max\{\|X\|_2,R f(u)\},\\
 \rho'(X,t)&=\max\{\|X\|_2+\eta R,\|z\|_q,R g(u)\}.
 \end{aligned}
\]
At $t=0$ the profile terms are omitted. The profiles are bounded
and the gauges are comparable to $\max(\|X\|_2,R)$, so these are
continuous symmetric homogeneous quasidistances. The horizontal
terms must allow for the shear while keeping the target test
values equal to one. Both requirements hold for $\eta>0$ with
$1+2\eta\le M$ and $\eta M(R_2+1)\le1$.

Under the shear $(x,z,t)\mapsto(x+\eta h(t),z,t)$ each displacement
with $t\ne0$ changes $u$ to $u+v$ for some $v\in S$, reversing
endpoints if necessary. Its bounds are $1,M$ by
\eqref{eq:propagate} and the horizontal estimate of
Proposition~\ref{prop:loss}, since $\|z\|_q\le M\|z\|_2$ by
concavity of $s^{q/2}$. Conversely every equivalence with bounds
$\alpha,\beta$ gives a linear isomorphism $A$ on $V$ with those
bounds by \eqref{eq:normal}. On the extra plane the target gauge
is $\|\cdot\|_q$ since it dominates $\|\cdot\|_2$. For its coordinate
vectors $e_1,e_2$ the parallelogram law gives
\[
 \frac{2^{2/q}}{\beta^2}
 \le \frac12\sum_{\pm}\|A^{-1}(e_1\pm e_2)\|_2^2
 =\sum_{i=1}^2\|A^{-1}e_i\|_2^2\le\frac{2}{\alpha^2}.
\]
Thus $\beta/\alpha\ge M$, proving optimality of the shear.

It remains to test the equivariant maps. The identity has bounds
$1/H,MH$ by the profile caps and $1+\eta\le M$, hence distortion
at most $MH^2=L$. A target dilation and, if necessary, negation
put any equivariant isomorphism in the form $(X,t)\mapsto(PX,t)$
without changing its distortion. At $(0,1)$ its ratio of gauges
is $MH$. The target points $(\eta y_i,1)$ have gauge one, and
their preimages have gauge at least one. If the distortion were
below $L=MH^2$, every ratio
would therefore lie strictly between $1/H$ and $L$. On horizontal
vectors this implies $\|P\|\le L$ and $\|P^{-1}\|\le MH\le L$ in
Euclidean norm. Both $u_i=P^{-1}y_i$ must satisfy $f(u_i)<H$.
The bounds $R_i/L\le\|u_i\|\le LR_i$ and the choices of $R_1,R_2$ leave
only the annulus in \eqref{eq:annulus} about $y_i$ itself.
Since $y_1,y_2$ lie on a common ray,
$\|u_2-y_2\|=(R_2/R_1)\|u_1-y_1\|$. The lower bound $d_*/2$ in
the first annulus would therefore put $u_2$ at distance greater
than $k+2$ from $y_2$. This proves the lower bound $L$. The group
depends only on $n,b$.
\end{proof}

The length of a shortest relation in \eqref{eq:relation} depends
on $b$. Concavity excludes short relations near $b=1$, while for
prime powers there is an arithmetic obstruction at every length.

\begin{proposition}\label{prop:arithmetic}
We have $\ell_b\ge5$ for all $b>1$, with equality when $3^{1/b}=2$.
Moreover $\ell_b\to\infty$ as $b\downarrow1$. If $b=q^a$ for a
prime $q$ and an integer $a\ge1$, then $\ell_b=\infty$.
In particular the weights $1,2$ alone suffice to realize every
finite pair $1<M\le L$ if the dimension may vary.
\end{proposition}

\begin{proof}
One interval cannot give zero. In a relation on $2r+1$ intervals
every endpoint occurs at least twice, so there are at most $2r+1$
distinct endpoints. We test the relation against the function on
these endpoints which is zero at the first and rises by $d^p$
across each successive gap of length $d$. Each interval spans at
most $2r$ gaps. By concavity the rise across it divided by its
length to the power $p$ is between one and $(2r)^{1-p}$. Integrating
the function against the zero measure in \eqref{eq:relation} gives
$r+1\le r(2r)^{1-p}$. This excludes $r=1$ for every $p>0$ and
each fixed $r$ for $p$ sufficiently close to one. Conversely, if
$(r+1)^p=r$ for an integer $r\ge2$, take $r+1$ consecutive unit
intervals and subtract $r$ copies of their union. This gives
$\ell_b\le 2r+1$, in particular equality for $r=2$.

Suppose now that $b=q^a$ as above and that a relation exists.
Write $d_i=t_i-s_i$ and $w_i=d_i^{-1/b}$. In characteristic $q$
the $b$th power is additive. The identity $w_i^b d_i=1$ suggests
raising the endpoint equations to this power and pairing them with
the endpoint coordinates to recover the sign sum. Denominators
prevent a direct reduction, so we separate the lengths by valuation.

In the field generated over $\mathbb Q$ by the endpoints and weights,
let $\mathcal O$ be a valuation ring dominating $\mathbb Z_{(q)}$,
with maximal ideal $\mathfrak m$. To see that such a ring exists,
order the local subrings dominating $\mathbb Z_{(q)}$ by domination.
Unions of chains give upper bounds, so there is a maximal member
$\mathcal O$, with maximal ideal $\mathfrak m$.
If $x\ne0$ is outside it, then
$\mathfrak m\mathcal O[x]=\mathcal O[x]$, since otherwise one
could localize at a maximal ideal containing this extended ideal.
Writing $1=\sum_{j=0}^h c_jx^j$ with $c_j\in\mathfrak m$ shows
that $x^{-1}$ is integral, since $1-c_0$ is a unit. Thus
$\mathcal O[x^{-1}]$ is a finite module, and its extended ideal
is proper by Nakayama's lemma. The same localization argument
forces $x^{-1}\in\mathcal O$.

The classes of lengths are given by equality of $d_i\mathcal O$.
For a class with representative $d,w$, the terms with
$d_i/d\in\mathfrak m$ cancel upon identification of endpoints,
whereas those with $d_i/d\notin\mathcal O$ vanish upon reduction
of the normalized coefficients. On the surviving class the
$a$-fold Frobenius sends $w_i/w$ to the reciprocal of $d_i/d$.

Indeed, we identify endpoints which differ by an element of
$d\mathfrak m$ and sum their coefficient equations in
\eqref{eq:relation}. Both ends of each interval with
$d_i/d\in\mathfrak m$ then cancel. The remaining coefficients lie
in $\mathcal O$ after division by $w$. For $d_i/d\notin\mathcal O$
we have $(w_i/w)^b=d/d_i\in\mathfrak m$, so $w_i/w$ has zero
residue. The vertex equations modulo $\mathfrak m$ thus involve
only the chosen class, with signed coefficients $\epsilon_i w_i/w$.

We raise these equations to the $b$th power. In each connected
component of the remaining graph, a base endpoint $x_0$ gives
the vertex of $x$ the label $(x-x_0)/d$ in the residue field.
This is well defined since edges have length in $d\mathcal O$
and identified endpoints differ by $d\mathfrak m$. The labels at
the two ends of interval $i$ differ by $d_i/d$. Multiplying the
equations by the labels and summing therefore gives
\[
      0=\sum_{i\text{ in the class}}
             \epsilon_i (w_i/w)^b d_i/d
       =\sum_{i\text{ in the class}}\epsilon_i .
\]
Thus the sign sum of every class is divisible by $q$, contradicting
\eqref{eq:relation}.
\end{proof}

\subsection{Fixed dimension and bounded quasi-triangle constants}

An identity in \eqref{eq:relation} cancels the normalized increments
of \emph{every} curve. For the particular H\"older curve arising
from a shear, its finite-dimensional range gives cancellations
even when $\ell_b=\infty$. This explains the role of varying
dimension in Proposition~\ref{prop:range}. We first bound $L$
in terms of $M$ and the dimension of the horizontal center.
For abelian groups with fixed weights we then bound the ratio
independently of the multiplicities by controlling the
quasi-triangle constants.

\begin{proposition}\label{prop:dimension}
For homogeneous quasidistances with diagonalizable dilations of
weights $1,b$, $b>1$, the two optima satisfy $L\le M^{2d_0+1}$,
where $d_0=\dim(V\cap Z(\mathfrak n))$. This holds also for
nonabelian groups.
\end{proposition}

\begin{proof}
To cancel a single increment in the alternating comparison we
must express it as a sum of differences of increments, each with
coefficient one. Path connectedness lets us pass from a convex
hull to such a sum. More precisely, let $S$ be the nonempty
compact closure of a path connected set $S_0$ and suppose $S-S$
spans a space of dimension $d$. Then
\[
      K=\operatorname{conv}(S-S)\ \subset\
        \underbrace{(S-S)+\cdots+(S-S)}_{d\ {\rm summands}} .
\]
The zero-dimensional case is immediate. In the span of $S-S$,
the set $K$ contains a ball about zero. Thus for $0<\varepsilon<1/d$
the convex hull $P$ of a sufficiently fine finite net in $S_0-S_0$
lies in $K$ and contains $(1-\varepsilon)K$. A triangulation of
$\partial P$ using only its vertices extends to $P$ by coning to
zero. For each vertex $v=a-b$ choose a path $\gamma_v$
from zero to $v$ in $S_0-b$, parametrized on $[0,1]$ and constant
at $v$ from $1/d$ onwards. With $\lambda_v$ the piecewise linear
barycentric coordinates for the boundary vertices, put
\[
                  F(x)=\sum_v\gamma_v(\lambda_v(x)).
\]
At most $d$ terms are nonzero. If a linear functional $\xi$ is
maximal on $P$ at $x\in\partial P$ and $\max_K\xi=1$, each
active vertex has $\xi(v)\ge1-\varepsilon$. Since
$a-b\in S_0-b$ and $\xi(a-s)\le1$ for $s\in S_0$, its whole
path satisfies $\xi(\gamma_v)\ge-\varepsilon$. At least one
coordinate is at least $1/d$, so $\xi(F(x))\ge1-d\varepsilon$.

This boundary estimate forces the image of $F$ to contain the
interior of $(1-d\varepsilon)K$. Indeed, for $y$ in that interior,
Brouwer's theorem gives a fixed point of
$x\mapsto\operatorname{proj}_P(x+y-F(x))$, where the projection
is by nearest points. If $y-F(x)\ne0$ there, this vector defines
a supporting functional at $x$ with $\xi(y)>\xi(F(x))$, a
contradiction after normalization. Thus $y=F(x)$. Compactness of
the sum and $\varepsilon\downarrow0$ prove the inclusion.

Returning to \eqref{eq:normal} with bounds $1,M$, for fixed
$w=u+t$ let $S_0$ consist of the normalized increments of
$s\mapsto h(st)$ over all positive lengths. This is a bounded,
path connected set. Its closed convex hull contains zero, since
the average over $j$ consecutive unit increments is $O(j^{p-1})$
with $p=1/b$. Hence $S=\overline{S_0}\subset K$, by subtracting
zero from each point of $S$. As $S-S$ lies in $Z$, the inclusion
just proved expresses any one increment as a sum of at most $d_0$
differences. For each $v\in S$ we have
\[
      \rho(x,w)\le\rho'(Ax+v,B_0w)\le M\rho(x,w)
\]
by testing as in Proposition~\ref{prop:range} and taking limits.
The starting points are central and the shifts lie in $Z$.
Each difference now supplies a pair of opposite steps in the
alternating comparison. Cancelling the chosen increment in this
way gives bounds $M^{-d_0},M^{d_0+1}$ for the same linear part
at every $w$, proving the claim.
\end{proof}

\paragraph{Bounds independent of multiplicities.}
On an abelian group with diagonalizable $D$, projections onto
weight spaces give a different estimate. The distortion ratio
$\mathcal R$ admits a bound depending only on the set $\Lambda$
of distinct weights and a common constant $K\ge1$ in
$\rho(u+v)\le K(\rho(u)+\rho(v))$ for the two gauges, independently
of all multiplicities.

Indeed, each factor in the following product kills one of the other
weight spaces. Writing $\pi_a$ for projection onto $V_a$, we have
\[
 \prod_{b\in \Lambda\setminus\{a\}}(\delta_{2^{1/b}}-2\mathrm{Id})
 =\left(\prod_{b\in \Lambda\setminus\{a\}}(2^{a/b}-2)\right)\pi_a.
\]
Each factor on the left costs at most $K(2^{1/b}+2K)$ in either
gauge. Scalar multiplication on $V_a$ by $s$ costs $|s|^{1/a}$.
Thus $\rho(\pi_a v)\le P_a\rho(v)$ where
\[
 P_a=\prod_{b\in \Lambda\setminus\{a\}}
 \frac{K(2^{1/b}+2K)}{|2^{a/b}-2|^{1/a}}.
\]

Let $F$ fix zero and have bounds $\alpha,\beta$. It takes cosets
of $V_{\le a}=\bigoplus_{b\le a}V_b$ onto such cosets. In fact,
along a line of weight $b\le a$, increments in a component of
weight $c>a$ are $O(|t|^{c/b})$ in Euclidean norm, by homogeneity
and compactness. Subdivision gives constancy, and the same argument
for the inverse gives the reverse inclusion. This also holds for
$V_{<a}$. On $V_{\le a}/V_{<a}$ the quotient gauges are obtained
by taking infima over $V_{<a}$. They are continuous and proper by
compactness of bounded sublevel sets, and the induced bijection
has the same two bounds by taking infima over both cosets. On this single weight
space Corollary~\ref{cor:first} gives a linear map $A_a$ with both
bounds even without convexity, since the tangent limit there is
on the entire space.

Write $P_a=P_a^-P_a^+$, with the products restricted to $b<a$
and $b>a$, respectively. Denote the quotient gauge by $\bar\rho_a$.
Applying just the operator factors for $b>a$ to $v$ gives
$\lambda\pi_a v+w$ with $w\in V_{<a}$ and
$\lambda=\prod_{b>a}(2^{a/b}-2)\ne0$. Passing to the quotient
and dividing by $|\lambda|^{1/a}$ gives the first inequality in
\[
 \bar\rho_a(\pi_a v)\le P_a^+\rho(v),\qquad
 \rho(\pi_a v)\le P_a^-\bar\rho_a(\pi_a v).
\]
For the second, apply the factors for $b<a$ to $\pi_a v+w$ and
take the infimum over $w\in V_{<a}$. Thus for $A=\bigoplus_a A_a$
and target gauge $\rho'$,
\[
 \rho'(A_a\pi_a v)
 \le P_a^- \bar\rho'_a(A_a\pi_a v)
 \le P_a^-\beta\bar\rho_a(\pi_a v)
 \le P_a\beta\rho(v).
\]
Summing and applying the same argument to the inverse bounds the
ratio by the square of $K^{|\Lambda|-1}\sum_{a\in \Lambda} P_a$. In particular, true
distances with fixed weights have a uniform bound in this setting.

\paragraph{A uniform bound for two-weight distances.}
For distances of weights $1,b$ with $b>1$, the uniform bound
$\mathcal R\le9$ holds for diagonalizable dilations even on
nonabelian groups. In the notation
of Section~\ref{sec:loss}, the horizontal projection is contractive.
Indeed $\delta_{1/n}((x,w)^n)=(x,n^{1-b}w)$ has gauge at most
$\rho(x,w)$ and tends to $(x,0)$. Removing the horizontal component
by left multiplication then gives $\rho(0,w)\le2\rho(x,w)$.
Apply these two estimates to \eqref{eq:normal}. We obtain
\[
 \begin{aligned}
 \rho'(Ax,0)&\le\beta\rho(x,0)\le\beta\rho(x,w),\\
 \rho'(0,B_0w)&\le2\rho'(Ax+h(t),B_0w)\le2\beta\rho(x,w).
 \end{aligned}
\]
The sum bounds $\rho'(Ax,B_0w)$. The inverse of \eqref{eq:normal}
has the same form, with linear part $\Phi^{-1}$. Thus $\Phi$ and
its inverse have upper bounds $3\beta$ and $3/\alpha$, as claimed.

\section*{Formalization}
The Lean 4 proofs cover part of the argument. In global exponential
coordinates, with the group laws given by finite Lie expressions and
the dilations identified with the prescribed flows, a boundary
homeomorphism satisfying \eqref{eq:10} yields the Lie algebra isomorphism
and the unique speed for nontrivial factors. The passage from an
arbitrary quasi-isometry to this homeomorphism remains outside the
formalization. Integration assumes smooth global coordinates and the
semidirect product laws. The metric implication is proved for
Riemannian Lie groups with left-invariant norms.

For the boundary theorem, retaining both constants in Lean requires
the section condition for every proper invariant ideal. The reduction
to the stated flag remains analytic. In Corollary~\ref{cor:positive}
the dimension argument stops at a bilipschitz embedding with closed
image. The formal proofs include the interval arithmetic of
Proposition~\ref{prop:arithmetic}. They do not construct the
quasidistances realizing the prescribed distortions.

\section*{Scope of the companion computations}
The companion program \texttt{verify.py} uses exact integer and rational
arithmetic, including finite matrix exponentials and logarithms.
It samples the unipotent polynomial in \eqref{eq:21}, compares two kernel
filtrations and tests the transport in \eqref{eq:25} at six heights with
time factor $3/2$. It reconstructs three pencils from basis commutators,
compares the cross-ratio orbits, and checks the change of basis on
mixed brackets. Values at nine distinct finite parameters determine
each determinant of degree at most eight, and the basis checks extend
by bilinearity. The shear comparisons and the step-six tests of the
fiber rules, conjugation, \eqref{eq:29}, \eqref{eq:30} in both
directions and \eqref{eq:32} are finite samples. The program also
tests the radial profiles of Propositions~\ref{prop:loss}
and~\ref{prop:metric} at 408 parameter choices, with 136 choices of
$(s,s',q)$ for each of three values of $\gamma$. It tests the
recursion in Proposition~\ref{prop:range} on finite sets of shifts.
The program does not establish tracking, measure differentiation,
convergence of rescalings, the right-period lemma, the limiting
averaging argument or the distortion results. The proofs are analytic.

\paragraph{Author contributions and use of AI.}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.

\end{document}